\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=0.95in]{geometry}
\usepackage{titling}
\posttitle{\par\end{center}\vskip 0.2em}
\predate{}
\postdate{}

\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[hidelinks,
pdftitle={Tight Space Complexity for All Frequency Moments},
pdfauthor={Or Zamir (Tel Aviv University), written with ChatGPT}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb{E}}
\newcommand{\eps}{\epsilon}
\newcommand{\Prb}{\Pr}
\newcommand{\Var}{\mathop{\mathrm{Var}}}
\newcommand{\osc}{\mathop{\mathrm{osc}}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.65em}
\allowdisplaybreaks[2]
\title{Tight Space Complexity for All Frequency Moments}
\author{A note by Or Zamir (Tel Aviv University)\\[2pt]{\normalsize\itshape Written with ChatGPT}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine, up to constant factors, the space complexity of estimating the $p$-th frequency moment of an insertion-only stream of length $n$ up to a factor of $(1\pm\eps)$ in one pass, for every fixed $p\ge0$ and every $\eps>0$.

Our main result is for $1<p<2$. For $\eps\ge1/\sqrt n$, the known upper and lower bounds were $O(\log n/\eps^2)$ and $\Omega(\log n+1/\eps^2)$ bits, respectively. Thus, for $\eps=1/\sqrt{\log n}$, the gap was quadratic. We show that the lower bound is tight. In particular, the logarithmic factor shown to be necessary for estimating $F_2$ by Braverman and Zamir disappears as soon as we decrease the exponent by an arbitrarily small constant.

We also settle, up to a constant, the cases of $0<p<1$, $p>2$ and very small $\eps$. Here the bounds were already tight up to logarithmic factors in the space complexity itself.
\end{abstract}

\begin{quote}
\small
\noindent\rule{\linewidth}{0.3pt}\par\vspace{3pt}
\noindent\textbf{About this note.} The author's contribution to this note was primarily in suggesting the problems and directing the work. The proposed solutions were developed nearly independently by OpenAI's ChatGPT, which also did most of the writing. 
The proof for the main bound is a clever yet somewhat standard combination of existing tools.
The other logarithm-shavings mostly serve as a clean-up of the literature, and some were known to us in advance.
This note is not intended for publication.
\end{quote}

\section{Introduction}
We are given a stream of at most $n$ elements from a universe $U$. Denote by $f_x$ the number of occurrences of $x\in U$ in the stream. For a fixed $p\ge0$, we are asked to output, with probability at least $2/3$, a $(1\pm\eps)$-approximation of the $p$-th frequency moment
\[
                        F_p:=\sum_{x\in U} f_x^p.
\]
The elements arrive one at a time, in an arbitrary order, and we can only go over the stream once. How much space do we need? We assume $|U|=\poly(n)$ and $0<\eps\le c_p$ for a sufficiently small constant $c_p>0$. For the lower bounds we assume $|U|\ge n^2$.

The three most studied cases are $F_0$, the number of distinct elements in the stream, $F_1$, the length of the stream, and $F_2$, the number of ordered pairs of positions containing the same element.

Consider, for example, $\eps=1/\sqrt{\log n}$. The algorithm of Alon, Matias and Szegedy~\cite{AMS} for $F_2$ maintains $O(\log n)$ counters of $O(\log n)$ bits each. Can we estimate $F_2$ using only $O(\log n)$ bits, as we can for $F_0$~\cite{KNW}? Braverman and Zamir~\cite{BZ} recently showed that the answer is no. More generally, for $\eps\ge1/\sqrt n$ the space complexity of estimating $F_2$ is
\[
                    \Theta\left(\frac{\log(2+\eps^2 n)}{\eps^2}\right) \text{ bits}.
\]
What if we are interested in estimating, say, $F_{1.99}$?

For every fixed $1<p<2$ and $\eps\ge1/\sqrt n$, the best known upper bound was $O(\log n/\eps^2)$ bits~\cite{Indyk,small}, while the lower bound was only $\Omega(\log n+1/\eps^2)$ bits~\cite{Woo,BZ}. In our example the two bounds are $\log^2 n$ and $\log n$, respectively. An earlier version of~\cite{BZ} claimed that the lower bound for $F_2$ extends to this range of $p$. This claim was retracted in the revised version. We show that the smaller bound is tight for every such $p$.

\begin{theorem}\label{thm:small}
Let $1<p<2$ be fixed. For $\eps\ge 1/\sqrt n$, the space complexity of estimating $F_p$ is
\[
                     \Theta\left(\log n+\frac{1}{\eps^2}\right) \text{ bits}.
\]
\end{theorem}
Thus, for $\eps=1/\sqrt{\log n}$, estimating $F_{1.99}$ takes $\Theta(\log n)$ bits of space, while estimating $F_2$ takes $\Theta(\log^2 n)$ bits. Of course, the constants in Theorem~\ref{thm:small} may depend on $p$.

Theorem~\ref{thm:small} is the main result of this note. To see the difficulty, recall that the usual algorithms for both $F_{1.99}$ and $F_2$ maintain $O(1/\eps^2)$ sums, each taking $O(\log n)$ bits. How can we replace the product of these two quantities by their sum? Where can we use the fact that $1.99<2$?

In Section~\ref{sec:cos} we show how to replace an arbitrarily large number of sums by just three linear combinations of them, at the cost of introducing an error. The point is that for $p<2$ we can compensate for this error by applying the same idea to shorter and shorter intervals of the stream. We complete the proof in Sections~\ref{sec:bias}--\ref{sec:lb}, deferring the proofs of two auxiliary lemmas to Appendices~\ref{sec:seed} and~\ref{sec:pilotproof}.

\paragraph{The remaining cases.}
How much was left to be done for other values of $p$ and $\eps$? Denote the space complexity in bits by $S$. In our example for $1<p<2$, the known upper bound was of order $S^2$. In the remaining cases the upper bounds were already of the form $O(S\log^{O(1)}S)$.

\paragraph{The case of \texorpdfstring{$0\le p\le1$}{0 <= p <= 1}.}
For $\eps\ge1/\sqrt n$, Kane, Nelson and Woodruff~\cite{KNW} gave an optimal algorithm for estimating $F_0$ using $O(\log n+1/\eps^2)$ bits. For $0<p<1$ the lower bound of $\Omega(\log n+1/\eps^2)$ bits~\cite{Woo} was matched up to a logarithmic factor in the bound itself by Jayaram and Woodruff~\cite{JW}. For example, for $\eps=1/\sqrt{\log n}$ their algorithm uses $O(\log n\log\log n)$ bits. In Section~\ref{sec:below} we show that a simpler version of the algorithm of Theorem~\ref{thm:small} gives the tight bound of $\Theta(\log n+1/\eps^2)$ bits also for every fixed $0<p<1$.

The case of $p=1$ is different. Here the answer is $\Theta(\min\{\log n,\log\log n+\log(1/\eps)\})$ bits for all $\eps$, by the result of Nelson and Yu~\cite{NY} on approximate counting.

\paragraph{The case of \texorpdfstring{$p>2$}{p > 2}.}
For $p>2$ and $\eps\ge1/n^{1/p}$, Woodruff and Zhou~\cite{WZ} showed that $\Omega(n^{1-2/p}/\eps^2)$ bits are necessary. Here even for constant $\eps$ the lower bound is polynomial in $n$, so a factor of $\log n$ is only logarithmic in the lower bound. For a universe of size $n$, the algorithm of Ganguly~\cite{Gan} matches the lower bound up to a factor of $O(\log^2 n)$ in bits. For $p>3$ and constant $\eps$, Braverman, Katzman, Seidell and Vorsanger~\cite{BKSV} already gave a matching algorithm in this setting. In Section~\ref{sec:est} we give an algorithm using $O(n^{1-2/p}/\eps^2)$ bits for every fixed $p>2$ and every $\eps\ge1/n^{1/p}$, for any universe of size $\poly(n)$.

\paragraph{Very small errors.}
Notice that for every $p\ne1$ the bounds above reach $\Theta(n)$ bits. This happens at $\eps_0=1/\sqrt n$ for $p\le2$ and at $\eps_0=1/n^{1/p}$ for $p>2$. How much more space do we need if we decrease $\eps$ further? Clearly $O(n\log n)$ bits suffice, as we can simply store the stream.

Green-Maimon and Zamir~\cite{GZ} determined the answer for $F_2$. Their lower bound, obtained by a reduction from estimating the size of a set intersection, applies also to $0\le p<2$, $p\ne1$. In Section~\ref{sec:precise} we give a matching algorithm for these values of $p$ and prove matching upper and lower bounds for $p>2$. For every fixed $p\ne1$ and $\eps\le\eps_0$, the space complexity is
\[
       \Theta\left(n\left(1+\min\left\{\log n,\log\frac{\eps_0}{\eps}\right\}\right)\right)
       \text{ bits}.
\]
In particular, for $\eps=\eps_0/\log n$ the answer is $\Theta(n\log\log n)$ bits, while for $\eps=\eps_0/n^{0.01}$ we already need $\Theta(n\log n)$ bits. We present the algorithm for very small errors first, as we use it again in Section~\ref{sec:est}, replacing exact counters by approximate ones.

\paragraph{Conventions.}
We count space in bits, including the random bits the algorithm needs to remember, and make no attempt to optimize the update time. We assume that $p$ can be computed to $b$ bits of precision in $O(b)$ space, as is the case, e.g., for any fixed rational $p$. When we store the histogram exactly we allow the answer to be given as a sum of powers. The empty stream is handled separately. All logarithms are to base two unless denoted by $\ln$. We write $A\lesssim B$ for $A=O(B)$, allowing the implicit constant to depend on $p$, and $[m]=\{1,\ldots,m\}$. We identify $U$ with a set of integers. When counting distinct elements we take $0^0=0$.

\clearpage

\section{Estimating \texorpdfstring{$F_p$ for $1<p<2$}{Fp for 1 < p < 2}}\label{sec:cos}
Fix $1<p<2$ and $\eps\ge1/\sqrt n$. Denote $M:=\norm f_p=F_p^{1/p}$. Let us first assume that we are given an estimate $H$ of $M$ up to a constant factor. Following Indyk~\cite{Indyk}, let $Z$ be a symmetric $p$-stable random variable, normalized so that $\E[e^{itZ}]=e^{-|t|^p}$. Pick an independent copy $Z_x$ of $Z$ for every $x\in U$. By independence,
\[
         \E\left[\cos\left(\frac{\sum_x f_x Z_x}{H}\right)\right]
                 = \exp\left(-\frac{F_p}{H^p}\right).
\]
As $H=\Theta(M)$, the right hand side is bounded away from both zero and one. Hence, to estimate $F_p$ up to a factor of $(1\pm\eps)$ it suffices to estimate the expectation to within $c\eps$ for a sufficiently small constant $c$ and take a logarithm. This is the log-cosine estimator of Kane, Nelson and Woodruff~\cite{small}, used also in~\cite{JW}.

As the cosine is bounded, by Chebyshev's inequality it suffices to average $K=O(1/\eps^2)$ such cosines. To do so we would like to maintain the sums
\[
               X_j:=\sum_{x\in U} f_x Z_{j,x}\qquad (j\in[K]),
\]
where the $Z_{j,x}$'s are independent copies of $Z$. Upon seeing an element $x$ we simply add $Z_{j,x}$ to the $j$-th sum, for every $j\in[K]$. We are back to the problem we started with. We have $K$ sums and can afford only $O(K+\log n)$ bits of space.

\subsection{Why is \texorpdfstring{$p<2$}{p < 2} helpful?}
Suppose that all $n$ elements in the stream are distinct, and divide the stream into $t$ intervals of length $n/t$ each. The contribution of an interval to $X_j$ is distributed as $(n/t)^{1/p}Z$. Suppose that in estimating this contribution we make an error of mean zero and standard deviation $(n/t)^{1/p}$, independently for different intervals. The standard deviation of the sum of the errors, divided by $M$, is
\[
                 \frac{\sqrt t(n/t)^{1/p}}{n^{1/p}}=t^{1/2-1/p}.
\]
For $p=2$ we have gained nothing. For $p<2$ we can make the error as small as we wish by taking $t$ to be a sufficiently large constant. In particular, we could have afforded a much larger error in each interval.

The same calculation works for an arbitrary stream. For an interval $I$ denote by $f_I$ its frequency vector. Suppose we partition the stream into intervals with $\norm{f_I}_p\le\delta M$ each. As the frequencies are nonnegative and $p>1$, we have $\sum_I\norm{f_I}_p^p\le M^p$. Hence
\begin{equation}\label{eq:reason}
        \sum_I\norm{f_I}_p^2
          \le (\delta M)^{2-p}\sum_I\norm{f_I}_p^p
          \le \delta^{2-p} M^2.
\end{equation}
Thus, even if the standard deviation of the error on $I$ is $b^{10}\norm{f_I}_p$ for some $b\ge2$, it suffices to take $\delta$ to be a sufficiently small inverse polynomial in $b$ to make the standard deviation of the total error at most $M/b^{10}$.

How does this help us save space? We show that we can replace any $b$ of our sums within an interval by just \emph{three} linear combinations of them. When the interval ends we estimate each of the $b$ sums from these three numbers. In particular, if the intervals are sufficiently short we can take $b=K$.

There is an obvious problem with this suggestion. What are we going to do with the $K$ estimates once the interval ends? If we add each of them to a separate counter we seem to be back to maintaining $K$ counters. We will apply the same idea again, this time to longer intervals and to smaller groups of sums. Let us first see how to replace $b$ sums by three.

\subsection{Replacing many sums by three}\label{sec:three}

Let $v\in\R^b$ be given as a sum of vectors. For example, $v$ could be the contributions of an interval to $X_1,\ldots,X_b$, in which case every element of the interval adds one vector to $v$. We want to estimate each coordinate of $v$ without bias. A natural thing to do is to pick a vector $s$ of pairwise independent uniform signs, maintain $z=\langle s,v\rangle$ and estimate $v_j$ by $s_jz$. The problem is that a single large coordinate causes a large error in \emph{every other} coordinate. In our case even a single $p$-stable random variable has infinite second moment.

Suppose, however, that only one coordinate is nonzero. In this case two sums suffice to recover the vector \emph{exactly}. The sum of the entries gives us the value of this coordinate, and dividing the sum weighted by the indices by the first sum gives us its index. We use these same two sums to approximate $v$ and the signed sum to estimate the error of this approximation.

Denote by $\tau(v)$ the Euclidean norm of $v$ after removing a coordinate of largest absolute value. Equivalently, $\tau(v)=\min_{j,a}\norm{v-ae_j}_2$, where $e_j$ is the $j$-th unit vector.
\begin{lemma}\label{lem:compress}
From three linear combinations of the entries of $v$ we can compute a random vector $D_s(v)$ satisfying
\[
          \E[D_s(v)]=v,\qquad
          \norm{D_s(v)-v}_2^2\le O(b^5)\tau(v)^2.
\]
\end{lemma}
\begin{proof}
For a vector $s$ of pairwise independent uniform signs maintain
\[
            u=\sum_{j=1}^b v_j,\qquad w=\sum_{j=1}^b jv_j,
            \qquad z=\sum_{j=1}^b s_jv_j .
\]
Let $\ell$ minimize $|w-\ell u|$ over $\ell\in[b]$, breaking ties arbitrarily but independently of the signs. Put $\widehat v=ue_\ell$ and return
\begin{equation}\label{eq:decode}
       D_s(v)=\widehat v+s(z-s_\ell u)=\widehat v+ss^\top(v-\widehat v).
\end{equation}
As $\E[ss^\top]$ is the identity matrix this is unbiased. Let $j_*$ be an index of a coordinate of largest absolute value. Then $\norm{v-ue_{j_*}}_2\le(1+\sqrt b)\tau(v)$ and
\[
 |u|\cdot|\ell-j_*|\le 2|w-j_*u|\le 2b^{3/2}\tau(v).
\]
If $\ell\ne j_*$ the latter inequality bounds $|u|$ itself. In either case $\norm{v-\widehat v}_2=O(b^{3/2})\tau(v)$. The lemma follows as the operator norm of $ss^\top-I$ is at most $b+1$.
\end{proof}

Why is it enough to get rid of just one coordinate? Let $x_1,\ldots,x_b$ be the contributions of an interval $I$ to $b$ of our sums. Write $m=\norm{f_I}_p$. All we use here is that the $x_j$'s are pairwise independent and $\Prb[|x_j|>um]\lesssim u^{-p}$ for every $u>0$. Observe that
\[
                 \tau(x)^2\le\sum_{j<k}\min\{x_j^2,x_k^2\}.
\]
For a summand to exceed $tm^2$ both $|x_j|$ and $|x_k|$ must exceed $\sqrt t\,m$. By pairwise independence this happens with probability $O(t^{-p})$. Integrating for $t\ge1$ gives $\E[\tau(x)^2]\lesssim b^2m^2$, as $p>1$. Hence by Lemma~\ref{lem:compress},
\begin{equation}\label{eq:onegroup}
                  \E\norm{D_s(x)-x}_2^2\lesssim b^7\norm{f_I}_p^2.
\end{equation}
Notice where we used both inequalities $1<p<2$. We used $p>1$ to get a finite second moment after removing the largest coordinate. We use $p<2$ in~\eqref{eq:reason} to compensate for the factor of $b^7$.

Even though we use the same $Z_{j,x}$'s in all intervals, the errors on disjoint intervals are uncorrelated. Indeed, fix all the $Z_{j,x}$'s and pick the signs $s$ independently in each interval. The errors are now independent and have expectation zero. Thus we can sum~\eqref{eq:onegroup} over the intervals and apply~\eqref{eq:reason}.

\subsection{Which sums do we maintain?}
Suppose for example that $K=256$. In a short interval we maintain three linear combinations of all $256$ sums. When the interval ends we recover $256$ estimates. We divide them into $16$ groups of size $16$ each. For each group we add three linear combinations of its estimates to three counters. We use the same three linear combinations for all short intervals contained in a longer interval. Thus when the longer interval ends, we can again recover $256$ estimates. We now divide them into groups of size $4$, and so on.

What have we gained? At first we had to add up to $n$ numbers, and could afford $O(\log n)$ bits for each of only constantly many counters. A counter for a group of size $16$ only gets updated once per short interval. We can therefore choose the precision of this counter as a function of the number of short intervals, which we will bound independently of $n$.

In general, take $K$ to be the smallest power of two larger than $C_p/\eps^2$ for a sufficiently large constant $C_p$. For $i\ge0$ denote
\[
 b_i=2^{2^i},\qquad L=\min\{i:b_i\ge K\},\qquad d_i=\min\{b_i,K\}.
\]
At level $i$ we partition $[K]$ into consecutive groups of size $d_i$. Thus the group sizes are $2,4,16,256,\ldots$, with the last one rounded down to $K$. The intervals become shorter as $i$ increases. Each interval at level $i$ is a union of intervals at level $i+1$. We feed the elements of the stream to level $L$ and pass the estimates from level $i+1$ to level $i$.

Suppose that at level $i$ we have $\poly(b_i)$ intervals. A counter at level $i<L$ gets at most $\poly(b_{i+1})$ updates. As $b_{i+1}=b_i^2$, the space we expect to use for the counters, other than the three exact counters at level $L$, is
\[
                      O\left(\sum_{i=0}^{L-1}\frac{K}{b_i}\log b_i\right)=O(K).
\]
The choice of $b_{i+1}$ also makes the analysis of the error particularly simple. If we aim for an error of $M/b_i^C$ at level $i$, the error we get from level $i+1$ is only $M/b_i^{2C}$. For a large enough $C$ we can afford the polynomial loss of Lemma~\ref{lem:compress}.

\subsection{Choosing the random variables}
We have so far ignored the space needed for the random variables themselves. When we see an element $x$ for the second time we have to use the same $Z_{j,x}$'s we used the first time. We cannot afford to store these values. In fact, even a seed of length $\Theta(\log n\log K)$ is too long when $K=\log n$. We use the following lemma, proved in Appendix~\ref{sec:seed}. The reader may think of $Z$ as consisting of independent $p$-stable random variables, in which case~\eqref{eq:char} holds with no error.

\begin{lemma}\label{lem:rows}
For any fixed $D>0$, we can generate a random vector $Z$ indexed by $U$ using $O(\log n+\log^2 K)$ random bits. Any coordinate can be computed from these bits in the same space. All coordinates have polynomially bounded absolute values and a common denominator which is a polynomially bounded power of two. The signs are four-wise independent uniform signs, independently of the absolute values.

Let $v$ be a fixed nonzero frequency vector, $m=\norm v_p$ and $X=\sum_x v_x Z_x$. Then
\begin{align}
 \Prb[|X|>um]&\lesssim u^{-p} &&(u>0),\label{eq:tail}\\
 \left|\E e^{itX/m}-e^{-|t|^p}\right|&\le K^{-D} &&(|t|\le K^D),\label{eq:char}\\
 \Prb[|X|\le um]&\lesssim u+K^{-D} &&(u\ge0).\label{eq:small}
\end{align}
\end{lemma}

We use $K$ pairwise independent copies $Z_1,\ldots,Z_K$ of $Z$ and take $X_j=\langle Z_j,f\rangle$, as before. This takes only twice as many random bits as generating a single copy. In general, we generate $k$-wise independent uniform strings by evaluating a random polynomial of degree at most $k-1$ over a binary field and taking the appropriate number of bits. For constant $k$ this takes space linear in the bit lengths of the inputs and outputs. An irreducible polynomial of the required degree can be found by exhaustive search in space linear in the degree.

We use a constant number of additional copies of $Z$, independent of each other and of the $Z_j$'s, to estimate $M$ and decide how to partition the stream. In Section~\ref{sec:pilot} we describe the partition and an event of probability at least $0.98$ on which, in particular, our final estimate $H_*$ satisfies
\begin{equation}\label{eq:scale}
                     cM\le H_*\le CM
\end{equation}
for constants $c,C>0$. In analyzing the estimates we fix any choice of the additional copies for which this event holds.

\section{How accurately do we need to estimate the sums?}\label{sec:bias}
Suppose we can estimate every $X_j$ up to an additive error of $M/100$. How does this help us if we want to estimate $F_p$ to within a factor of $1\pm\eps$ for an arbitrarily small $\eps$? Even if our estimate of a sum is unbiased, the cosine of the estimate may be biased. For example, if the sum is zero and our estimate is equally likely to be $\delta H_*$ or $-\delta H_*$, in both cases we get $\cos\delta$ instead of one. Averaging more such cosines will not help.

Suppose that for one of every four sums, chosen at random, we could also compute the cosine exactly. We could use these cosines to estimate the \emph{average error} of our approximations. This is useful precisely because the errors are small. For example, if each error is at most $1/100$, the variance of a random error is at most $1/10000$. In fact, we can get away with computing a slightly better approximation for one of every four sums, an even better one for one of every sixteen sums, and so on. We already have such approximations. We just have to decide which of them to keep.

Let $Y_{ij}$ be our estimate of $X_j$ obtained by adding the estimates for $j$ over all intervals at level $i$. Denote $g_j=\cos(X_j/H_*)$ and $g_{ij}=\cos(Y_{ij}/H_*)$. We will show that
\begin{equation}\label{eq:goal}
                       \E[(g_{ij}-g_j)^2]\lesssim b_i^{-6}.
\end{equation}
Why is this accuracy sufficient? If we had all the estimates, we could write
\[
       \frac1K\sum_j g_{Lj}=\frac1K\sum_j g_{0j}
              +\sum_{i=1}^L\frac1K\sum_j(g_{ij}-g_{i-1,j}).
\]
By~\eqref{eq:goal} the later differences in this sum are very small in mean square. We will therefore sample fewer and fewer terms when estimating their averages. We make no assumptions on the dependence between the errors, even for different $j$'s.

For $1\le i\le L$, partition $[K]$ into consecutive groups of $d_i$ indices and pick one index from each group uniformly at random. Denote the set of chosen indices by $S_i$. Make all the choices independently, also independently of the estimates. Let $S_0=[K]$ and $S_{L+1}=\varnothing$. We estimate $\exp(-F_p/H_*^p)$ by
\begin{equation}\label{eq:tel}
 T=\frac1K\sum_{j=1}^K g_{0j}+
         \sum_{i=1}^L\frac{d_i}{K}\sum_{j\in S_i}(g_{ij}-g_{i-1,j}).
\end{equation}
Thus at level $i$ we only have to keep running totals for indices in $S_i\cup S_{i+1}$. In particular, at level $L$ we only keep one running total. A group at any level needs at most two such totals. It is important that our choice of which totals to keep does not affect the estimates themselves.

\begin{lemma}\label{lem:correct}
Assuming~\eqref{eq:goal}, we have $\E[(T-\exp(-F_p/H_*^p))^2]=O(1/K)$.
\end{lemma}
\begin{proof}
Condition on all the estimates. Taking expectation only over the $S_i$'s, the sum telescopes and we get $\E[T\mid(g_{ij})]=\frac1K\sum_j g_{Lj}$. Bounding each variance by the corresponding second moment, we have
\[
 \Var(T\mid(g_{ij}))\le
 \sum_{i=1}^L \frac{d_i}{K^2}\sum_{j=1}^K (g_{ij}-g_{i-1,j})^2.
\]
By~\eqref{eq:goal} the expected square of the difference at level $i$ is $O(b_{i-1}^{-6})$. This explains why we can afford to keep only one out of every $b_i=b_{i-1}^2$ indices, or one index at the last level. The expectation of the right hand side is
\[
                O\left(\frac1K\sum_{i=1}^L b_i b_{i-1}^{-6}\right)
                  =O\left(\frac1K\sum_{i=1}^L b_{i-1}^{-4}\right)=O(1/K).
\]
By convexity, the expected squared difference between $\frac1K\sum_j g_{Lj}$ and $\frac1K\sum_j g_j$ is $O(b_L^{-6})$. Finally, the $g_j$'s are pairwise independent and bounded by one in absolute value, and by~\eqref{eq:char} their expectation differs from $\exp(-F_p/H_*^p)$ by at most $K^{-D}$. This proves the lemma, taking $D\ge1$.
\end{proof}

By~\eqref{eq:scale}, $\exp(-F_p/H_*^p)$ belongs to a fixed closed interval contained in $(0,1)$. Round $T$ to the nearest point of this interval and return $-H_*^p\ln T$ for the rounded value of $T$. As the derivative of $\ln$ is bounded on this interval and $H_*^p=O(F_p)$, the expected squared error is $O(F_p^2/K)$. Choosing $C_p$ large enough gives the desired probability of success. We can compute each cosine to within $K^{-3}$ and perform the final arithmetic in $O(\log n)$ bits.

\section{Partitioning the stream}\label{sec:pilot}

We would like to have few intervals at each level and at the same time guarantee that the norm of each interval is small. For a stream of distinct elements it suffices to divide the stream into intervals of equal length. For a general stream this might be a very bad idea. For example, suppose that one element appears $n^{1/p}$ times consecutively and all other elements appear once. A single interval of length $n^{1/p}$ may account for half the moment.

A natural suggestion is to estimate the norm of the current interval and end the interval when this estimate is large enough. There are two difficulties with this suggestion. We do not know the norm of the entire stream, and we cannot afford to keep even one exact counter for each level. The latter would already require $\Theta(\log n\log\log K)$ bits. We use the \emph{same} constant number of sums to estimate the norm of the entire stream and to decide when to end intervals at all levels.

Write $f(t)$ for the frequency vector of the prefix of length $t$, and $f_I=f(t)-f(s)$ for an interval $I=(s,t]$. Let $R$ be the number of additional independent copies of $Z$ used to obtain~\eqref{eq:scale}. Denote the vector of the $R$ sums on $f(t)$ by $P_t$, where $P_0=0$. We maintain $P_t$ exactly. Let $\osc_I P$ be the maximum of $\norm{P_j-P_k}_\infty$ over $s\le j,k\le t$. For example, had we remembered $P_s$, we could use $\norm{P_t-P_s}_\infty$ as an estimate of the norm of $(s,t]$. As we only wish to compare this quantity with a certain threshold, it suffices to remember $P_s$ rounded to a multiple of the threshold.

At level $i$ we aim for intervals of norm roughly $r_i M$, where $r_i=b_i^{-A}$ for a sufficiently large integer $A$ depending only on $p$. Recall that the gain in~\eqref{eq:reason} is given by the exponent $2-p$. We can therefore afford to lose a little in the exponent of $r_i$ when estimating the norm of an interval. Denote
\[
               \gamma=2-p,\qquad \eta=\gamma/10000.
\]
We take $D=1000A+100$ in Lemma~\ref{lem:rows}. The particular constants here and in the rest of the proof are of no importance.

\subsection{When to end an interval}
We divide the stream into consecutive parts, each with its own guess $H$ for $M$. Start with $H=1$. Before processing the $t$-th element, compute $P_t$. If $\norm{P_t}_\infty>H$, finish the current part just before this element and double $H$ until $H\ge\norm{P_t}_\infty$. There will be one more reason for doubling $H$, described below. Denote the value of $H$ in the last nonempty part by $H_*$.

Within a part we maintain a partition into intervals for each $0\le i\le L$. At level $i$ we use the threshold $H r_i$. If $H r_i<1$, even one element is too large. We use a separate interval for each update and call the level inactive. Otherwise, at the beginning of an interval, say after $s$ elements, remember
\[
                         \left\lfloor P_s/(H r_i)\right\rfloor
\]
coordinatewise. As $\norm{P_s}_\infty\le H$, this only takes $O(\log(1/r_i))$ bits. End the interval after element $t$ if the corresponding vector for $P_t$ differs by at least two in some coordinate. Whenever we end an interval we also end all current intervals at finer levels. At the end of a part we finish all its intervals. Thus each level $i$ interval is a union of level $i+1$ intervals.

Finally, if we ended too many intervals at some level we suspect that our guess $H$ was too small. For every level, including inactive ones, we allow at most $N_i=r_i^{-10}$ intervals per part. If we reach this number, start a new part with twice the guess before the next element. Simultaneous reasons for ending an interval count only once. The counters for this rule also take $O(\log(1/r_i))$ bits per level.

\subsection{How many intervals do we get?}
There are two ways in which the above rule could go wrong. The sums might change substantially too many times, forcing us to increase $H$ even when it is already large enough. Alternatively, the sums might hardly change throughout an interval of large norm. The following lemma, proved in Appendix~\ref{sec:pilotproof}, rules out both possibilities.

\begin{lemma}\label{lem:pilot}
For a sufficiently large constant $R$, with probability at least $0.98$ all of the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\norm{P_{\rm end}}_\infty\gtrsim M$ and $\max_t\norm{P_t}_\infty\lesssim M$. For every $a>0$ there are at most $O(a^{-8})$ pairwise disjoint intervals $(s,t]$ with $\norm{P_t-P_s}_\infty\ge aM$.
\item For every $K^{-300A}\le a\le1$ and every interval $I$,
\[
             \osc_I P\le10aM\quad\Longrightarrow\quad
             \norm{f_I}_p\lesssim M a^{1-\eta}.
\]

\end{enumerate}
\end{lemma}

Assume the event of Lemma~\ref{lem:pilot} holds. Once $H\ge M$, we never have to double $H$ because of the number of intervals. Indeed, for an inactive level the entire stream has length at most $M^p<r_i^{-p}$. For an active level $i$, each interval except possibly the last ended because of a change of at least $H r_h$ in some sum at some level $h\le i$. For a fixed $h$ these changes occur over disjoint intervals. By part (a) of the lemma there are at most $1+C\sum_{h\le i}r_h^{-8}<N_i$ intervals, for sufficiently large $A$. Together with the bounds on $P_t$ this proves~\eqref{eq:scale}. Even if the event fails, $H$ stays polynomially bounded, as all sums are polynomially bounded and at a sufficiently large polynomial guess all levels are active and no interval needs to end before the end of the stream.

\subsection{How small are the intervals?}\label{sec:intervalbound}
We still have to deal with the fact that $H$ could be much smaller than $M$ in the first few parts. When estimating $X_j$ at level $i$ we can afford to lose the contribution of a prefix of sufficiently small norm. We will therefore analyze the intervals only in parts for which
\begin{equation}\label{eq:recent}
                         H\ge Mr_i^{100}.
\end{equation}
The algorithm does not need to know which parts satisfy~\eqref{eq:recent}. Notice that if this inequality holds for $i$ it holds for every $h\ge i$ as well.

\begin{lemma}\label{lem:intervalbound}
In a part satisfying~\eqref{eq:recent}, for each active level $h\ge i$,
\begin{equation}\label{eq:block}
       \max_{I}\frac{\norm{f_I}_p}{H}\lesssim r_h^{1-101\eta},
       \qquad \sum_I \frac{\norm{f_I}_p^2}{H^2}\lesssim r_h^{\gamma/2},
\end{equation}
where $I$ ranges over the intervals of level $h$ in this part. For every $h\ge i$, active or inactive, the norm of the entire part is $O(Hr_h^{-100\eta})$.
\end{lemma}
\begin{proof}
Except for its last element, an interval at level $h$ has oscillation at most $4H r_h$. Apply Lemma~\ref{lem:pilot}(b) with $a=H r_h/M\ge r_L^{101}\ge K^{-202A}$, using the trivial norm bound $M$ if $a>1$. The last element adds at most one, which is at most $H r_h$. This proves the first inequality. Applying the same argument with $a=H/M$ to the prefix through the end of the part proves the assertion about the entire part. Finally, as in~\eqref{eq:reason}, multiply the sum of the normalized $p$-th powers by the maximum normalized norm to the power $2-p$. This gives the second inequality since
\[
                    (1-101\eta)(2-p)-100p\eta\ge\gamma/2 .\qedhere
\]
\end{proof}

\section{Maintaining the estimates in small space}\label{sec:round}

We now have a partition of the stream, and we know which linear combinations to keep in each interval. It remains to decide to what precision to keep them. This is important even for an interval consisting of one element, as writing down a single $Z_{j,x}$ may take $\Theta(\log n)$ bits.

For each interval $I$ denote by $x_I$ the vector of the $K$ sums on $I$, i.e., $x_{I,j}=\langle Z_j,f_I\rangle$. We describe the algorithm in two steps. First, we allow our counters to grow arbitrarily large, but specify the accuracy to which we round each number. We then bound the range of the counters as well.

\subsection{Adding estimates for consecutive intervals}
At level $i$ partition the $K$ indices into consecutive groups of size $d_i$. Thus the shorter the intervals, the larger the groups. Recall that every group is contained in a single group at the next level. For an interval $I$ at level $i$, we produce a vector $z_I$ estimating $x_I$. If the level is inactive, $I$ is a single update and we simply take $z_I=x_I$.

If the last level $L$ is active, we have one group of size $K$. For this group we maintain the three sums of Lemma~\ref{lem:compress} exactly, adding the contribution of each update to the three sums. When the interval ends, we use~\eqref{eq:decode} to obtain $z_I$.

At every other active level $i$, we do the following. Let $I_1,\ldots,I_t$ be the intervals at level $i+1$ making up $I$. We would like to apply Lemma~\ref{lem:compress} to $\sum_{k=1}^t z_{I_k}$ within each group. Recall that there are at most $N_{i+1}=r_i^{-20}$ such additions in the entire part. Thus if each addition incurs an error of at most $Hr_i^{40}$, even the sum of the absolute values of these rounding errors is at most $Hr_i^{20}$ per coordinate. Denote $\Delta_i=H r_i^{40}$. Before adding each $z_{I_k}$ we round each coordinate to one of the two adjacent multiples of $\Delta_i$, preserving its expectation. For example, we round $3.2\Delta_i$ up with probability $0.2$. All roundings are independent given their inputs. We maintain the three linear combinations of the sum of these rounded vectors in each group and use~\eqref{eq:decode} when $I$ ends. We use fresh signs for every group and interval, independently of the random sums $X_j$.

Notice that the definition of $z_I$ does not involve the sets $S_i$ of Section~\ref{sec:bias}. As soon as a coordinate of $z_I$ is produced we use it for two purposes. We pass it to the preceding level, if there is one, and, if its index $j$ is in $S_i\cup S_{i+1}$, we add it to the estimate $Y_{ij}$. We will specify the rounding in the latter addition separately.

The only difference from the calculation in Section~\ref{sec:three} is that the three sums are now computed on estimates which themselves contain errors. The following lemma shows that these errors remain small.

\begin{lemma}\label{lem:acc}
Fix a part satisfying~\eqref{eq:recent}. For every $h\ge i$ and $j\in[K]$,
\[
 \E\left[\left(\sum_I(z_{I,j}-x_{I,j})\right)^2\right]
       =\sum_I\E[(z_{I,j}-x_{I,j})^2]\le H^2 r_h^{\gamma/4},
\]
where $I$ ranges over the intervals of level $h$ in this part.
\end{lemma}
\begin{proof}
Condition on all the $Z_j$'s. By induction, all errors have mean zero, and the errors on disjoint intervals are independent. Indeed, both the rounding and~\eqref{eq:decode} preserve the expectation conditional on their inputs. This proves the equality. To prove the inequality we now average over the $Z_j$'s as well.

Denote by $E_h$ the maximum, over $j$, of the sum on the right divided by $H^2$. An inactive level has $E_h=0$. Set $E_{L+1}=0$. Fix a group at an active level $h$. For an interval $I$ of this level let $v_I$ be the vector in this group to which we apply~\eqref{eq:decode}. Restrict $x_I$ to the same group. For any one coordinate the expected squared error in $v_I$, summed over $I$ and divided by $H^2$, is at most
\[
                   E_{h+1}+N_{h+1}r_h^{80}=E_{h+1}+r_h^{60}.
\]
Indeed, the errors from the finer intervals add in variance as above, and for each such interval the additional rounding has conditional mean zero and variance at most $\Delta_h^2$. At level $L$ the input is exact. For the entire group we multiply this bound by $d_h$.

It remains to account for the error introduced by the three sums. As $\E[z_I\mid v_I]=v_I$ within this group, the expected squared errors add. By Lemma~\ref{lem:compress}, the bound on $\E[\tau(x_I)^2]$ in Section~\ref{sec:three} and $\tau(v_I)\le\tau(x_I)+\norm{v_I-x_I}_2$, we have
\[
 \E\norm{z_I-x_I}_2^2
 \lesssim d_h^5\left(d_h^2\norm{f_I}_p^2+\E\norm{v_I-x_I}_2^2\right).
\]
Summing over $I$, using Lemma~\ref{lem:intervalbound} and bounding the error of one coordinate by that of the entire group gives
\[
                 E_h\le C b_h^{10}\left(r_h^{\gamma/2}+E_{h+1}+r_h^{60}\right).
\]
This is the reason for squaring the group size at every step. By induction $E_{h+1}\le r_{h+1}^{\gamma/4}=r_h^{\gamma/2}$. As $r_h=b_h^{-A}$, taking $A$ sufficiently large gives $E_h\le r_h^{\gamma/4}$.
\end{proof}

\subsection{Bounding the counters}
A uniform bound on all the random sums at all times would cost us too much. However,~\eqref{eq:goal} only asks for a bound for a \emph{fixed} $i$ and $j$. An exceptionally large value in an unrelated group is of no consequence to this estimate. We use the following two rules.
\begin{enumerate}[label=(\roman*)]
\item At each active level $h<L$, replace any incoming coordinate of absolute value larger than $H r_h^{-50}$ by zero before rounding. At level $L$ continue to store the three sums exactly when active.
\item To compute $Y_{ij}$, add the $j$-th coordinate of every $z_I$ at level $i$ to a running total, also when this level is inactive. Before this addition replace values of absolute value larger than $H r_i^{-50}$ by zero and round to the nearest multiple of $\Delta_i$. Whenever $H$ increases round the old total once to the new precision. These roundings can be deterministic.
\end{enumerate}
These rules give the desired space bound immediately. For (i), each group receives at most $r_h^{-20}$ vectors per part and each coefficient in the three sums is at most $b_h$ in absolute value. Thus each sum, stored in units of $\Delta_h$, takes $O(\log(1/r_h))$ bits. For (ii), there are at most $r_i^{-10}$ additions in each part. As the different values of $H$ increase geometrically, the total has absolute value at most $C H r_i^{-60}$ and also takes only $O(\log(1/r_i))$ bits.

\begin{lemma}\label{lem:range}
The resulting estimates satisfy~\eqref{eq:goal}.
\end{lemma}
\begin{proof}
Fix $i,j$. Consider first a part satisfying~\eqref{eq:recent}. Run the two versions of the algorithm with the same randomness, up to the first time that replacing a value by zero can affect the estimate in question. At each level $h\ge i$, it suffices to consider the single group containing $j$. Indeed, every index in this group belongs to the group containing $j$ at level $h+1$.

By Lemma~\ref{lem:intervalbound}, the norm of any interval within the part is $O(Hr_h^{-100\eta})$. By~\eqref{eq:tail}, the probability that a particular true coordinate entering level $h$ exceeds $Hr_h^{-50}/2$ in absolute value is $O(r_h^{p(50-100\eta)})$. There are at most $b_h r_h^{-20}$ such coordinates. By Lemma~\ref{lem:acc}, the probability that any corresponding error exceeds the same threshold is at most $4b_h r_h^{100}$, using the bound on the \emph{sum} of the squared errors for each coordinate. The same bounds apply to rule (ii) at level $i$, which involves at most $N_i$ intervals. Summing over $h\ge i$, the probability that any of the relevant values is replaced by zero is $O(r_i^{25})$.

There are at most $O(1+\log(1/r_i))$ parts satisfying~\eqref{eq:recent}, so the total failure probability in this calculation is $O(r_i^{24})$. On the complementary event the deterministic rounding of running totals in these parts costs at most $O(\sum_H H r_i^{30})=O(Mr_i^{30})$, including changes of precision. For the algorithm before bounding the counters, the $L_2$ norm of the sum of the errors in these parts is at most $O(\sum_H H r_i^{\gamma/8})=O(Mr_i^{\gamma/8})$ by Lemma~\ref{lem:acc}. We use the unconditional second moment to bound the contribution on the complementary event.

Finally, all earlier parts form a single prefix. The absolute value retained from them is at most $O(Mr_i^{40})$ by rule (ii). The oscillation on this prefix is at most $2M r_i^{100}$, so its norm is $O(Mr_i^{100(1-\eta)})$ by Lemma~\ref{lem:pilot}. Hence the probability that the absolute value of its true projection exceeds $M r_i$ is $O(r_i^{p(99-100\eta)})$.

On each exceptional event simply bound the difference between the cosines by two. Otherwise use that the cosine is $1$-Lipschitz and that $H_*=\Theta(M)$. We get
\[
       \E[(g_{ij}-g_j)^2]\lesssim
       r_i^{24}+r_i^{\gamma/4}+r_i^2+r_i^{p(99-100\eta)}
       \lesssim b_i^{-6},
\]
as required, taking $A$ sufficiently large as a function of $p$.
\end{proof}

\subsection{Space usage}
We store a constant number of exact sums for deciding when to end the intervals, and at most three more at level $L$. Each fits in $O(\log n)$ bits by Lemma~\ref{lem:rows}. At level $i$ there are $K/d_i$ groups, and we keep at most $2K/d_i$ running totals. The index chosen within a group and the seed for its pairwise independent signs each take $O(\log b_i)$ bits. Including all counters and the rounded starting values for the intervals, the space used is
\[
 O\left(\log n+\log^2 K+\sum_{i=0}^L(1+K/d_i)\log(1/r_i)\right)
        =O(\log n+K),
\]
since $\sum_i(\log b_i)/b_i=O(1)$ and $\log b_L=O(\log K)$. At the end of an interval we can compute and pass the coordinates in~\eqref{eq:decode} one at a time. If many intervals end together we finish the finer ones first. At no point do we store the entire vector $z_I$. Unbiased rounding of a dyadic number can be performed with fresh random bits using $O(\log n)$ working space. The space bound holds for every choice of the randomness.

By Lemmas~\ref{lem:range} and~\ref{lem:correct} the probability of failure is at most $0.02+O(1/(K\eps^2))<1/3$ for a sufficiently large $C_p$, where the first term accounts for Lemma~\ref{lem:pilot}. This proves the upper bound of Theorem~\ref{thm:small}.

\section{The lower bound}\label{sec:lb}
We include the proof of the known lower bound for completeness. We use the reduction from estimating the size of a set intersection, as in~\cite{GZ}. The argument works for every fixed $p\ge0$ other than $p=1$.

Suppose Alice gets the first part of the stream and Bob gets the rest. Alice can send Bob the state of the algorithm after her part, and Bob can continue with fresh randomness. By taking the median of a constant number of independent estimates we may assume the failure probability is at most $10^{-4}$.

\subsection{Why do we need \texorpdfstring{$\Omega(1/\eps^2)$}{Omega(1/epsilon squared)} bits?}
For two sets $A,B$ given consecutively as a stream, we have
\[
                    F_p=|A|+|B|+(2^p-2)|A\cap B|.
\]
This holds also for $p=0$. As $p\ne1$, an estimate of $F_p$ determines $|A\cap B|$ up to an additive error of $O(\eps(|A|+|B|))$ if the two set sizes are known.

Suppose Alice encodes a binary string of length $m$ by inserting the pairs $(j,X_j)$ for $j\in[m]$. Bob includes each possible pair in his set independently with probability $1/2$. If Alice's message leaves a constant fraction of her bits undetermined, we expect Bob to have an error of order $\sqrt m$ in estimating the size of the intersection. On the other hand, the algorithm gives an error of $O(\eps m)$. Taking $m$ to be a sufficiently small constant times $1/\eps^2$ gives the lower bound.

We give the details for a slightly more general case, as we will use it again for very small $\eps$. If Alice uses a larger alphabet, Bob can only afford to ask about some of the indices.

\begin{lemma}\label{lem:intersection}
Let $2\le r\le m$, $2m\le n$ and $\eps^2mr\le c$ for a sufficiently small constant $c=c(p)$. Estimating $F_p$ requires $\Omega(m\log r)$ bits of space.
\end{lemma}
\begin{proof}
Let $\ell=\lfloor m/r\rfloor$. Alice receives a uniform string $X\in[r]^m$ and takes $A=\{(j,X_j):j\in[m]\}$. Bob picks $\ell$ different indices uniformly at random. For each of the chosen indices $j$, he puts each of the $r$ elements $(j,y)$ in $B$ independently with probability $1/2$. In particular, $|B|\le m$ and $|U|\ge n^2$ suffices. Bob can estimate the intersection up to $C_p\eps m$ additive error. Taking $c$ sufficiently small, we have
\[
                 2C_p\eps m<\sqrt{\ell/32},
\]
since $\ell\ge m/(2r)$ and $\eps^2 mr\le c$.

Let $\Pi$ be Alice's message. Given $\Pi$, draw an independent $X'$ from the conditional distribution of $X$ given $\Pi$. Denote the corresponding set by $A'$. The same output of Bob is accurate for both inputs except with probability at most $2\cdot 10^{-4}$. Hence
\begin{equation}\label{eq:posterior}
             \Prb\left[\big||A\cap B|-|A'\cap B|\big|\ge\sqrt{\ell/32}\right]
                    \le 2\cdot10^{-4}.
\end{equation}

We claim that this is impossible unless $X$ and $X'$ are typically close. Fix $X,X'$ at Hamming distance at least $m/4$. The expected number of chosen indices on which they differ is at least $\ell/4$, so with probability at least $1/8$ at least $\ell/8$ such indices are chosen. Given the chosen indices, if $d$ of them differ then $Y=|A\cap B|-|A'\cap B|$ is a sum of $d$ independent differences of two fair bits. In particular, $\E Y^2=d/2$ and $\E Y^4\le3(\E Y^2)^2$. By Cauchy--Schwarz, $\Prb[Y^2\ge \E Y^2/2]\ge1/12$. As $\E Y^2/2=d/4\ge\ell/32$, this gives a conditional probability at least $1/96$ for the event in~\eqref{eq:posterior}, given the two strings. We conclude that the probability of distance at least $m/4$ is at most $96\cdot 2\cdot10^{-4}<0.02$.

The expected fraction of different indices is therefore at most $0.27$. Given $X'$, we can specify $X$ by specifying the indices on which they differ and one of $r-1$ values at each such index. By subadditivity of entropy and concavity of the binary entropy function $H_2$,
\[
 H(X\mid\Pi)=H(X\mid\Pi,X')\le mH_2(0.27)+0.27m\log(r-1).
\]
Subtracting from $H(X)=m\log r$ gives $\Omega(m\log r)$ bits of information in the message.
\end{proof}
For $r=2$ and $m=\lfloor c/(2\eps^2)\rfloor$ we obtain the desired $\Omega(1/\eps^2)$ lower bound, as $\eps\ge1/\sqrt n$.

\subsection{Why do we need \texorpdfstring{$\Omega(\log n)$}{Omega(log n)} bits?}
Choose $2^{\Omega(n)}$ subsets of size $\lfloor n/2\rfloor$ of a set of size $4n$ with pairwise intersections at most three quarters of their size. Such a family exists by taking random subsets and applying a union bound (for a fixed subset, the probability another one contains any fixed $j$ of its elements is at most $8^{-j}$). For two different prefixes $A,A'$ from the family, continue both with $A$. The two correct answers differ by a constant factor depending only on $p$. Thus the distributions of the states after the prefixes must have total variation distance at least $1/3$. Here we use that any randomness remembered across the cut is part of the state.

With $s$ bits of space these distributions belong to the unit ball of $\ell_1$ in dimension $2^s$. The balls of radius $1/4$ around them are disjoint and contained in a ball of radius $5/4$. Comparing volumes gives $2^{\Omega(n)}\le 5^{2^s}$, so $s=\Omega(\log n)$. This completes the proof of Theorem~\ref{thm:small}.

\clearpage
\section{The case of \texorpdfstring{$0<p<1$}{0 < p < 1}}\label{sec:below}
We turn to the remaining cases. Let us start with the one for which we can reuse most of the proof of Theorem~\ref{thm:small}. For $0<p<1$, Jayaram and Woodruff~\cite{JW} already gave an algorithm using
\[
  O\left(\frac{1}{\eps^2}\left(\log\log n+\log\frac1\eps\right)
                          +\log n\log\frac1\eps\right)
\]
bits of space. Denoting $S=\log n+1/\eps^2$, this is $O(S\log S)$. In particular, for our example of $\eps=1/\sqrt{\log n}$ the gap was between $\log n$ and $\log n\log\log n$.

\begin{theorem}\label{thm:below}
Let $0<p<1$ be fixed. For $\eps\ge 1/\sqrt n$, the space complexity of estimating $F_p$ is
\[
                     \Theta\left(\log n+\frac{1}{\eps^2}\right) \text{ bits}.
\]
\end{theorem}
The lower bound follows from Section~\ref{sec:lb}. For $p=0$ the same result is due to Kane, Nelson and Woodruff~\cite{KNW}. For $p=1$ we are simply asked to estimate the length of the stream~\cite{NY}.

\paragraph{Rounding every update.}
Recall that for $1<p<2$ we went to some trouble to avoid rounding a sum on each update. To see why the situation is different here, consider a stream of $n$ distinct elements. The scale of a random sum is now $n^{1/p}\gg n$. Even the sum of the \emph{absolute values} of the $n$ updates is typically only of order $n^{1/p}$.

More generally, write $\norm v_p=(\sum_x|v_x|^p)^{1/p}$ also when $p<1$. Lemma~\ref{lem:rows} holds in this range as well, with the additional guarantee
\begin{equation}\label{eq:absolute}
             \Prb\left[\sum_x v_x|Z_x|>u\norm v_p\right]\lesssim u^{-p}
\end{equation}
for every fixed frequency vector $v$ and $u>0$. This follows from the proof in Appendix~\ref{sec:seed}.

Suppose we round an update $x$ to one of the adjacent multiples of $\Delta$, preserving its expectation. The variance of the error is the product of the distances to the two adjacent multiples, and is therefore at most $\Delta|x|$. Thus by~\eqref{eq:absolute} we can afford to round every update, even if $\Delta$ is much larger than most of the updates. We can dispense with both the partition into short intervals and the three sums of Lemma~\ref{lem:compress}.

We use the estimator of Section~\ref{sec:bias}, with the same parameters $b_i,r_i,\eta$ and $\Delta_i=H r_i^{40}$ as before, taking $A$ sufficiently large depending on $p$. Start with $H=1$ and double it until $H\ge\norm{P_t}_\infty$ before processing element $t$. We use part (a) of Lemma~\ref{lem:pilot} and part (b) for prefixes only. Both still hold, as shown in Appendix~\ref{sec:pilotproof}. In particular $H_*=\Theta(M)$, and the norm of every part satisfying~\eqref{eq:recent} is $O(Hr_i^{-100\eta})$, by applying (b) to the prefix ending with the part.

For $j\in S_i\cup S_{i+1}$, in a part with guess $H$, add each update $Z_{j,x}$ independently rounded as above to a multiple of $\Delta_i$. Keep the counter between $\pm H r_i^{-60}$ by rounding to the nearer endpoint whenever it leaves this range. Add the result of each part to a running total and round this total when $H$ increases. This has the same space bound as before.

Fix $i,j$ and a part satisfying~\eqref{eq:recent}. By~\eqref{eq:absolute} and the bound on the norm of the part, except with probability $O(r_i^{p(10-100\eta)})$ the sum of the absolute values of the updates is at most $H r_i^{-10}$. Fix any such updates. Before imposing the range restriction, the variance of the sum of the rounding errors is at most $\Delta_i H r_i^{-10}=H^2 r_i^{30}$. The probability that at any point their partial sum exceeds $Hr_i$ in absolute value is at most $r_i^{28}$. Indeed, stop at the first such point and observe that the remaining errors have conditional mean zero, so the expected final square is at least the expected square at the stopping time. Otherwise we never leave the allowed range and the error in this part is at most $Hr_i$.

There are $O(1+\log(1/r_i))$ such parts and their guesses sum to $O(M)$. For the earlier prefix use the same argument as in Lemma~\ref{lem:range}, as we only used Lemma~\ref{lem:pilot}(b) for a prefix there. Consequently~\eqref{eq:goal} holds for sufficiently large $A=A(p)$, completing the upper bound of Theorem~\ref{thm:below}.

\clearpage
\section{Very small errors}\label{sec:precise}
What happens if $\eps$ is smaller than $1/\sqrt n$? For $p<2$, $p\ne1$, already at $\eps=1/\sqrt n$ we need $\Omega(n)$ bits, while with $O(n\log n)$ bits we can simply store the stream. Thus the entire range left to determine is between $n$ and $n\log n$. In particular the ratio is at most logarithmic in the space bound itself. For $p=2$ this was done by Green-Maimon and Zamir~\cite{GZ}. For $p>2$ the same question arises starting at $\eps=1/n^{1/p}$, by the lower bound of Woodruff and Zhou~\cite{WZ}.

\begin{theorem}\label{thm:precise}
Let $p\ge0$, $p\ne1$, be fixed, and denote $q=\max\{2,p\}$. For $\eps\le 1/n^{1/q}$, the space complexity of estimating $F_p$ is
\[
          \Theta\left(n\log\left(2+\min\left\{n,\frac{1}{\eps^2 n^{2/q}}\right\}\right)\right) \text{ bits}.
\]
\end{theorem}
In particular, we get the same bound for all $0\le p\le2$ other than $p=1$, including $F_0$ and $F_2$. Equivalently, if $\eps$ is smaller by a factor of $2^j$ than the value at which we need linear space, the bound is $\Theta(n(1+j))$ bits until $j$ reaches $\Theta(\log n)$.

\subsection{Why does hashing suffice?}
Suppose first that $p=2$ and $\eps=1/\sqrt n$. If we hash the elements of the stream into $n$ buckets and store the number of elements in each bucket, we can do so using $O(n)$ bits. Simply write down the counts in unary, separated by zeros. However, the sum of the squares of the counts may be quite far from $F_2$. For example, if all $n$ elements of the stream are distinct, each of the $\binom n2$ pairs collides with probability $1/n$ and adds two to the error if it does. The expected estimate is $2n-1$.

One can easily correct for the expected number of collisions in this example. For general $p$ it is less clear how to do so. What we will use instead is that the errors due to collisions are small \emph{in each bucket}, in the sense made precise below.

Recall how we corrected the bias of a cosine in Section~\ref{sec:bias}. We estimated a random subset of the cosines more accurately and used them to estimate the average error. Here we can estimate the contribution of a bucket more accurately simply by partitioning it into several smaller buckets. Each time we do so, we reduce the probability that any two fixed elements collide. We will split a bucket into \emph{four} buckets with probability \emph{one half}. Thus, in expectation we keep only half of the stream at each successive level, while the probability of a collision decreases by a factor of four.

\subsection{Refining a random subset of the buckets}\label{sec:treehash}
Let $m\ge n$ be a power of two to be chosen later. Hash the elements of $U$ into $m$ buckets. Further partition each bucket into four buckets, each of these into four buckets, and so on, for $J=\ceil{\log(20n)}$ steps. Specifically, we use a hash function mapping $U$ into binary strings of length $\log m+2J$ and take the prefix of length $\log m+2i$ at level $i$. We use $(\ceil{2p}+4)$-wise independence. The probability that any two distinct elements appearing in the stream are mapped to the same bucket at level $J$ is at most $n^2/(2m4^J)<1/100$.

For a bucket $v$ denote by $b_v=\sum_{x\in v}f_x$ its load, and by $P_v=\sum_{x\in v}f_x^p$ its contribution to $F_p$. We would like to replace $P_v$ by $b_v^p$, which is easy to compute. More generally, suppose that for every bucket we visit we have some estimate $A_v$ of $P_v$. For the time being we use $A_v=b_v^p$. In Section~\ref{sec:est} we use estimates of the loads as well.

We visit all buckets at level zero. Having visited a bucket $v$ at level $i<J$, we toss a fair coin $I_v$. If $I_v=1$ we visit all four of its children. Otherwise we visit none of them. The coins within a level are pairwise independent, and the randomness used at different levels, for the original hash function, and for estimating loads, is independent. Thus the probability of visiting any given bucket at level $i$ is $q_i=2^{-i}$. Denote the set of visited buckets at this level by $S_i$.

Suppose we wish to estimate the sum of the contributions of the four children of $v$. We start with $A_v$ and, if $I_v=1$, add twice the difference between this sum and $A_v$. Repeating this for all levels, we return
\begin{equation}\label{eq:est}
       \widehat F=\sum_{v\in S_0}A_v+
       \sum_{i=0}^{J-1}\frac{1}{q_{i+1}}
       \sum_{\substack{v\in S_i\\ I_v=1}}
         \left(\sum_{w\text{ a child of }v}A_w-A_v\right).
\end{equation}
This is an online algorithm. Given an element, we can check which of the buckets on its path are visited. We only have to store information about nonempty buckets. When computing the answer we may enumerate all buckets, recomputing the choices of the coins from their seeds.

Had we used $P_v$ in place of every $A_v$, the first sum would be $F_p$ and all other summands would vanish. Subtracting these two expressions and collecting the coefficient of each $A_v-P_v$, we get
\begin{equation}\label{eq:res}
 \widehat F-F_p=\sum_{i=0}^{J-1}\frac{1}{q_i}\sum_{v\in S_i}(1-2I_v)(A_v-P_v)
               +\frac{1}{q_J}\sum_{v\in S_J}(A_v-P_v).
\end{equation}
At the last level we always use exact loads. Thus the last sum vanishes whenever there are no collisions at that level.

The useful property of~\eqref{eq:res} is that the estimate at $v$ can depend arbitrarily on all previous levels. We only need to fix it before tossing the coins at its own level. More precisely, given any numbers $e_v$ determined before tossing these coins, we have
\begin{equation}\label{eq:choice}
 \E\left[\left|\frac{1}{q_i}\sum_{v\in S_i}(1-2I_v)e_v\right|\right]
 \le\frac{1}{q_i}\left(\sum_{v\in S_i}e_v^2\right)^{1/2}.
\end{equation}
Here the expectation is over these coins only. This follows by bounding the expectation of the absolute value by the square root of the second moment and using pairwise independence.

\subsection{The error due to collisions}
\begin{lemma}\label{lem:collisions}
Let $q=\max\{2,p\}$. Summing over all $V\ge n$ buckets of one level, we have
\[
 \E\sum_v(b_v^p-P_v)^2\lesssim \frac{n^{1-2/q}F_p^2}{V}
 \qquad\text{and}\qquad
 \E\sum_v b_v^p\lesssim F_p.
\]
\end{lemma}
\begin{proof}
Let $s_v$ be the number of distinct elements of positive frequency in bucket $v$. Conditioned on two fixed distinct elements being mapped to the same bucket, the expected value of $s_v^{\ceil{2p}+2}$ for their bucket is bounded by a constant. Indeed, expanding the corresponding power of the number of other elements in their bucket, terms involving $j$ distinct elements contribute at most $O(n^j/V^j)$, by the independence of the hash function. The same argument holds for the bucket of one fixed element. This already gives the second bound, as $b_v^p\le s_v^{\max\{p-1,0\}}P_v$ for nonempty buckets.

For the first bound we need only consider buckets with $s_v\ge2$. Let $a\ge b$ be the two largest frequencies in $v$. For $0\le p\le1$ the absolute error is at most $(s_v-1)b^p$. For $p>1$, by the mean value theorem it is at most $p(s_va)^{p-1}s_v b$. Thus, for $0\le p\le2$, in both cases its square is at most
\[
              O\left(s_v^{2\max\{1,p\}}\sum_{\substack{x,y\in v\\x\ne y}} f_x^p f_y^p\right).
\]
Here we used $a^{p-1}b\le (ab)^{p/2}$ for $1<p\le2$. Each pair collides with probability $1/V$, so the desired bound follows by the conditional estimate above. For $p>2$ we instead get an upper bound of
\[
       O\left(\frac{1}{V}\sum_{x\ne y}f_x^{2p-2}f_y^2\right)
       \le O\left(\frac{F_p^{2-2/p}\cdot n^{1-2/p} F_p^{2/p}}{V}\right),
\]
where we used $2p-2>p$ and the fact that there are at most $n$ nonzero frequencies.
\end{proof}

Using~\eqref{eq:choice} for $e_v=b_v^p-P_v$, and then averaging over the previous coins and the hash function, the expected absolute value of the $i$-th term of~\eqref{eq:res} is at most
\[
   \frac{1}{q_i}\left(q_i\cdot O\left(\frac{n^{1-2/q}F_p^2}{m4^i}\right)\right)^{1/2}
             =O\left(2^{-i/2} F_p\sqrt{\frac{n^{1-2/q}}m}\right).
\]
Consequently, for $\eps\le n^{-1/q}$, choosing $m$ to be a sufficiently large constant times $n^{1-2/q}/\eps^2$ suffices by Markov's inequality. We apply the inequality to the sum of the absolute values of the first $J$ terms and separately bound the probability of a collision at the last level. We will also use this argument when $\eps$ is up to a constant factor larger, taking $m\ge n$.

\subsection{Space usage}\label{sec:encoding}
We use the following simple observation several times. A multiset of $t$ elements of $[V]$ can be stored in $O(t\log(2+V/t))$ bits, in addition to $O(\log n)$ bits for the parameters when $t,V=\poly(n)$. Sort the elements, and use a prefix-free encoding for the differences between consecutive elements, starting at zero. For a difference $d$, write the binary length of $d+1$ in unary, followed by the binary representation of $d+1$. The bound follows by concavity, as the differences sum to at most $V$. Additional information associated with each element can be written next to it. We can always update such a list by scanning it and writing a new copy.

If $1/(\eps^2n^{2/q})\ge n$, store the original histogram exactly. Otherwise $m=O(n^2)$. For level $i$, store the multiset of visited bucket names with their multiplicities. Its expected size, counting multiplicities, is at most $nq_i$. The space bound for the final size bounds the space used at any earlier time as well. By concavity, the expected value of this bound, summed over all levels, is at most
\[
 O\left(\sum_{i=0}^J nq_i\log\left(2+\frac{m4^i}{nq_i}\right)+\log^2 n\right)
          =O\left(n\log(2+m/n)\right).
\]
We abort if we exceed a sufficiently large constant times this bound, losing probability at most $1/100$. This proves the upper bound of Theorem~\ref{thm:precise}.

All sums in~\eqref{eq:est} have polynomially many terms of polynomial weight. Thus inverse-polynomial additive precision per term suffices, using $O(\log n)$ bits of working space. We reserve, say, half the error allowance for the arithmetic throughout.

\subsection{The lower bound for very small errors}
Suppose first that $p\le2$. In Lemma~\ref{lem:intersection} we used an alphabet of size two. We can now afford a larger alphabet. Take
\[
 m=\lfloor c'n\rfloor,\qquad
 r=\max\left\{2,\left\lfloor\min\left\{m,\frac{1}{\eps^2 n}\right\}\right\rfloor\right\},
\]
where $c'$ is sufficiently small. Then $\eps^2mr\le 2c'$ and the lemma gives exactly the required bound.

For $p>2$ a slightly different choice of Bob's set is useful. Bob would like to learn a single bit of one of Alice's symbols. He can make the effect of this bit larger by inserting several copies of each element he uses.

Let $b=\eps n^{1/p}$. First suppose $b$ is smaller than a sufficiently small constant. Alice again has a string of independent uniform symbols, now of length $\lfloor n/4\rfloor$ over an alphabet of size $r$, where $r$ is
\[
                      \min\{n,c b^{-p/(p-1)}\}
\]
rounded down to a power of two, for a sufficiently small constant $c>0$. We assume $r\ge2$. As before, Alice inserts $(j,X_j)$ for each index $j$. Bob wishes to learn one particular bit of $X_j$, where we represent the alphabet by all binary strings of length $\log r$. For each symbol $y$ having this bit set, Bob inserts $h=\lfloor(n/r)^{1/p}\rfloor$ copies of $(j,y)$. We chose $h$ so that Bob's contribution to the moment is of order $n$, as is Alice's. The length is at most $n$, since Bob uses only $r/2$ symbols and $rh\le n$.

The two possible values of $F_p$ are
\[
        \lfloor n/4\rfloor+(r/2)h^p\quad\text{and}\quad
        \lfloor n/4\rfloor+(r/2)h^p+(h+1)^p-h^p-1.
\]
Both are $O(n)$ and their difference is $\Omega(h^{p-1})$. As
$\eps n/h^{p-1}\lesssim b r^{1-1/p}\le c^{1-1/p}$, Bob can recover the bit. Each bit thus has conditional entropy at most $H_2(1/3)$ given Alice's message. Indeed, the best deterministic predictor does at least as well as the randomized one, and it suffices to specify whether it was wrong. Subadditivity gives a lower bound of $\Omega(n\log r)=\Omega(n\log(2+\min\{n,b^{-2}\}))$ bits. For $b$ between a small constant and one the $\Omega(n)$ bound at $b=1$ proved in Appendix~\ref{sec:largelb} suffices by monotonicity.

\clearpage
\section{The case of \texorpdfstring{$p>2$}{p > 2}}\label{sec:est}
It remains to consider $p>2$ and $\eps\ge1/n^{1/p}$. Woodruff and Zhou~\cite{WZ} proved a lower bound of $\Omega(S)$ bits for $S=n^{1-2/p}/\eps^2$. Here $S$ is polynomial in $n$ even for constant $\eps$. Thus $\log n=\Theta(\log S)$, and saving a factor of $\log n$ amounts to saving a logarithmic factor in the space bound itself.

For a universe of size $n$, for example, the algorithm of Ganguly~\cite{Gan} uses $O(n^{1-2/p}(\eps^{-2}+\eps^{-4/p}\log n))$ \emph{words}, giving $O(S\log^2 S)$ bits. For $p>3$ and constant $\eps$, Braverman, Katzman, Seidell and Vorsanger~\cite{BKSV} already obtained $O(S)$ bits in this setting.

\begin{theorem}\label{thm:large}
Let $p>2$ be fixed. For $\eps\ge 1/n^{1/p}$, the space complexity of estimating $F_p$ is
\[
                      \Theta\left(\frac{n^{1-2/p}}{\eps^2}\right) \text{ bits}.
\]
\end{theorem}
We give a proof of the lower bound in Appendix~\ref{sec:largelb}. For the upper bound we use the algorithm of Section~\ref{sec:precise}, with one change. Instead of keeping the load of each bucket exactly, we approximate it.

\subsection{How many appearances of an element can we miss?}
Suppose first that $F_p$ is of order $n$. A single element appearing $n^{1/p}$ times may account for a constant fraction of $F_p$. Missing the first $T:=\eps n^{1/p}$ appearances of such an element changes its contribution by only $O(\eps n)$. Thus we would like to start counting it by the time it has appeared $T$ times. To see where the bound in Theorem~\ref{thm:large} comes from, suppose the first $T$ appearances are evenly spaced. If we sample each position with probability $1/T$, and remember the sampled element for $O(n/T)$ steps, we have a constant probability of seeing it again. At any point in time we remember about
\[
                    \frac{n}{T^2}=\frac{n^{1-2/p}}{\eps^2}
\]
elements. There are two obvious problems with this calculation. Remembering the name of an element takes $\Theta(\log n)$ bits, and the appearances need not be evenly spaced.

Following~\cite{BKSV}, we initially remember only a few bits of information about an element, and remember more and more bits as we see more occurrences of it. Roughly speaking, there are at most $O(n/u^{p-1})$ occurrences of elements of frequency at least $u$. We can therefore afford to wait about $u$ times as long for the next $u$ occurrences. We gain a factor of $u^{p-2}$, which pays both for remembering more bits and for trying different spacings between occurrences. To deal with an arbitrary order of the stream, we show that of the first $O(T)$ appearances of any particular element, many give us a good opportunity to start counting it. We bound the number of these opportunities that we lose because the algorithm runs out of space, even if at some points in the stream it runs out of space with probability close to one.

The precise guarantee we need is given in the following lemma. If $F_p$ increases by a factor of $2^p$, an element accounting for half the moment appears twice as many times. Thus we can afford to miss twice as many of its appearances. This explains the dependence on $F_p$ in~\eqref{eq:tracker}. In Appendix~\ref{sec:tracker} we first prove a weaker version using a word per counter. Already this gives $O(S\log S)$ bits for an arbitrary polynomial size universe. The rest of Appendix~\ref{sec:tracker} is devoted to saving this last logarithmic factor.

\begin{lemma}\label{lem:tracker}
Let $N,T\ge1$ be powers of two. Consider a stream of length at most $N$ over a universe of size $V$. There is a one-pass algorithm producing estimates $g_x$ of the frequencies $f_x$ such that for every fixed $x$,
\begin{equation}\label{eq:tracker}
  0\le g_x\le f_x,\qquad
  \E[(f_x-g_x)^2]\lesssim T^2\max\left\{1,\left(\frac{F_p}{N}\right)^{2/p}\right\}.
\end{equation}
The space usage in bits is
\[
       O\left(\frac{N}{T^2}\log\left(2+\frac{V}{N}\right)+\log^{O(1)}n\right),
\]
where $N,V\le\poly(n)$. The algorithm is not given $F_p$.
\end{lemma}
The estimates are represented as a list containing only elements with nonzero estimates. Each estimate is the number of appearances of the element in some suffix of the stream. The suffix may be different for different elements.

\subsection{Why is a guarantee for each element sufficient?}
Lemma~\ref{lem:tracker} gives no guarantee that the errors in estimating even two different frequencies are uncorrelated. In particular, simply summing the $p$-th powers of our estimates may give a rather poor estimate of $F_p$. This is where we use the random choice of which buckets to split. It allows us to add the squares of the errors even if all errors have the same sign.

Recall the algorithm of Section~\ref{sec:treehash}. If we take $m=n$ buckets at level zero, the error due to collisions is of order $F_p/n^{1/p}$. This is already small enough for Theorem~\ref{thm:large}, up to a constant factor. The problem is that we use $O(n)$ bits of space. We would like to reduce the space by a factor of about $T^2$, at the cost of increasing the error by a factor of $T$.

Suppose for simplicity that $F_p=\Theta(n)$ and that for every bucket we can estimate its load up to an additive error of $T$. If the estimate of a load $b$ is between $b-T$ and $b$, the error in its contribution is $O(Tb^{p-1})$. Summing these errors could be too expensive. However, recall that in~\eqref{eq:choice} we sum their \emph{squares}. If $\sum_v b_v^p=O(F_p)$ then
\[
             \sum_v (T b_v^{p-1})^2\le O(T^2 F_p^{2-2/p}),
\]
which is exactly what we need at the first level. In fact, an expected squared error of $O(T^2)$ per bucket suffices.

\subsection{When the length of the stream is not known}
The streams we obtain by sampling buckets may be much shorter than their length bounds. When $F_p<N$, we would like to replace the error bound $O(T)$ in root mean square by $O(T(F_p/N)^{1/p})$. To do so, we run the algorithm on successively longer parts of the stream. In a part of length $b$, reducing $T$ by a factor of $(N/b)^{1/p}$ exactly compensates for using $b$ in place of $N$ in the error bound. We can even reduce it by a slightly larger factor, as long as the factor is smaller than $(N/b)^{1/2}$, by the quadratic dependence of the space on $1/T$. Choose a rational constant $\alpha$ satisfying
\begin{equation}\label{eq:alpha}
                           \frac1p<\alpha<\frac12.
\end{equation}
Divide the stream into consecutive parts of lengths $b=1,2,4,\ldots$, possibly ending in the middle of the last part. Run Lemma~\ref{lem:tracker} on each part separately with length bound $b$ and parameter $T(b/N)^\alpha$ rounded down to a power of two. Use an exact histogram if the parameter is smaller than two. Keep the answers for all parts and sum them for each element.

As soon as we start the part of length $b$, we have seen at least $b$ elements, including the first one of the part. Thus $F_p\ge b$. By the triangle inequality in $L_2$, the square root of the expected squared error for any fixed element is at most
\begin{equation}\label{eq:tighttracker}
 C T\sum_{b\le N}(b/N)^\alpha (F_p/b)^{1/p}
                  \lesssim T(F_p/N)^{1/p}.
\end{equation}
On the other hand, the space apart from the additive polylogarithmic term is at most
\[
  O\left(\frac{N}{T^2}\sum_{b\le N}(b/N)^{1-2\alpha}
                  \left(\log(2+V/N)+\log(N/b)\right)\right)
       =O\left(\frac{N}{T^2}\log(2+V/N)\right).
\]
The sums are over powers of two. The first is dominated by its last term because $\alpha>1/p$, and the second is bounded by a convergent series because $\alpha<1/2$. This explains why the assumption $p>2$ is convenient here. We can sum the estimates by repeated scans of the lists without storing a new list of elements. The argument also works for real $T\ge1$ by rounding down.

\subsection{How accurately should we estimate each load?}
Round $n$ up to a power of two. Take $1\le T\le n^{1/p}$ and $m=n$ in Section~\ref{sec:treehash}. At level $i$, give the algorithm the stream of names of visited buckets, with one update to the corresponding bucket for every original update whose bucket is visited. This is a stream over a universe of size $V_i=n4^i$. Each visited bucket $v$ has frequency exactly $b_v$ in this stream. Denote its $p$-th moment by $F^{(i)}=\sum_{v\in S_i}b_v^p$.

Each time we go down a level we divide the expected length of the stream by two. As before, we use this saving to estimate the frequencies more accurately. We would like to use a length bound of $nq_i$ and error parameter $Tq_i^\alpha$. The length, however, is only $nq_i$ in expectation, and a constant probability of failure at each level is too much. We therefore increase the length bounds slightly so that the failure probabilities sum to a small constant.

More precisely, choose a rational $\zeta$ satisfying
\[
                  0<\zeta<\min\{1-2\alpha,\alpha-1/p\}.
\]
At level $i$ use~\eqref{eq:tighttracker} with parameter $T_i=Tq_i^\alpha$ and length bound $N_i$ obtained by rounding $C n q_i^{1-\zeta}$ up to a power of two. Use exact counts for $T_i<2$. In particular the counts at level $J$ are exact, since $T\le n^{1/p}$ and $\alpha>1/p$. Abort if a length bound is exceeded. Write $g_v$ for the resulting estimate and take $A_v=g_v^p$ in~\eqref{eq:est}. The randomness used for estimating the counts is independent of all the hash functions used to choose the buckets and the visits.

The space is at most
\[
 O\left(\frac n{T^2}\sum_{i=0}^J q_i^{1-\zeta-2\alpha}(1+i)
                 +\log^{O(1)}n\right)=O(n/T^2),
\]
as $\log(2+V_i/N_i)=O(1+i)$ and $n/T^2\ge n^{1-2/p}$ is polynomial in $n$.

\begin{lemma}\label{lem:largeaccuracy}
With probability at least $2/3$ the estimate differs from $F_p$ by at most $C'_p TF_p/n^{1/p}$.
\end{lemma}
\begin{proof}
In~\eqref{eq:res} write $A_v-P_v=(b_v^p-P_v)-(b_v^p-g_v^p)$. We already showed that the sum of the absolute values of the contributions of the first differences over the internal levels is $O(F_p/n^{1/p})$ in expectation. It remains to bound the contributions of the second differences.

Let $G_i$ be the event that the length of the stream at level $i$ is at most $N_i$ and that $F^{(i)}\le Cq_i^{1-\zeta}F_p$. The expectations of the two quantities are at most $nq_i$ and $O(q_i F_p)$, respectively, the latter by Lemma~\ref{lem:collisions}. Thus the probability that some $G_i$ fails is $O(\sum_i q_i^\zeta/C)<0.02$ for a sufficiently large $C$. It is important here that $G_i$ is determined before tossing the coins $I_v$ at level $i$. We bound the contribution of level $i$ multiplied by the indicator of $G_i$, without conditioning on the events at later levels. For this calculation we may run each level separately, regardless of whether we abort at other levels.

Fix the buckets and visits through level $i$ satisfying $G_i$. Write $M=F_p^{1/p}$. By~\eqref{eq:tighttracker}, and as $0\le g_v\le b_v$, for every visited bucket we have
\begin{equation}\label{eq:perbucket}
 \left(\E[(b_v^p-g_v^p)^2]\right)^{1/2}
 \lesssim b_v^{p-1} Tq_i^\alpha (F^{(i)}/N_i)^{1/p}
 \lesssim b_v^{p-1} Tq_i^\alpha M/n^{1/p}.
\end{equation}

To apply~\eqref{eq:choice} we would like to bound $\sum_v b_v^{2p-2}$ in terms of $\sum_v b_v^p$. As $2p-2>p$, we need an upper bound on the largest load. This suggests treating separately buckets whose load alone would account for the entire expected moment at this level. For these buckets we just sum the errors in absolute value. More precisely, for $b_v>Mq_i^{1/p}$ use
$\sum b_v^{p-1}\le F^{(i)}/(M q_i^{1/p})$. By~\eqref{eq:perbucket}, their expected absolute contribution is at most
\[
                O(TF_p n^{-1/p}q_i^{\alpha-1/p-\zeta}).
\]
For all other buckets use~\eqref{eq:choice}. As $\sum b_v^{2p-2}\le (Mq_i^{1/p})^{p-2}F^{(i)}$ over these buckets, their expected absolute contribution is at most
\[
 \frac{C_p Tq_i^\alpha M}{q_i n^{1/p}}
       \left((Mq_i^{1/p})^{p-2}F^{(i)}\right)^{1/2}
      \lesssim TF_p n^{-1/p}q_i^{\alpha-1/p-\zeta/2}.
\]
Both bounds sum to $O(TF_p/n^{1/p})$. Apply Markov's inequality and add the probabilities of a failure of some $G_i$ and of a collision at the last level.
\end{proof}

To finish the reduction, for $\eps n^{1/p}\ge 2C'_p$ take $T$ to be $\eps n^{1/p}/C'_p$ rounded down to a power of two. For $1\le\eps n^{1/p}<2C'_p$, the algorithm of Section~\ref{sec:precise} uses $O(n)=O(n^{1-2/p}/\eps^2)$ bits. This proves the upper bound of Theorem~\ref{thm:large}, assuming Lemma~\ref{lem:tracker}.

\clearpage
\appendix
\section{Generating the random sums in small space}\label{sec:seed}
We prove Lemma~\ref{lem:rows} for $0<p<2$, including the additional bound~\eqref{eq:absolute} for $p<1$. The problem of using few random bits for stable projections was studied, among others, by Indyk~\cite{Indyk} and Kane, Nelson and Woodruff~\cite{small}. We give the construction here since the additive dependence on $\log n$ is important for our application.

To explain the idea, suppose that the universe had size $\poly(K)$, and each random variable we wanted to generate used $O(\log K)$ bits. As we only need to approximate the expectation of a product of bounded functions, a simple recursive construction would suffice using $O(\log^2 K)$ bits in total. In our case both the size of the universe and the precision to which we generate the variables depend on $n$.

We first generate a list of $\poly(K)$ possible absolute values for each element of the universe. We do this using only pairwise independence, even between different entries of the same list. We would like to choose one entry from each list independently. We show two things. First, for any fixed projection and argument of the characteristic function, with high probability we can ignore all but $\poly(K)$ lists. Every entry of every other list makes a small contribution, and the random signs make their sum small as well. Thus, after hashing, we can use the recursive construction to choose the indices into the lists. Second, after averaging over these indices, pairwise independence of all the list entries suffices.

\subsection{Generating one variable}
Put $\delta=K^{-D-3}$. We need a nonnegative random variable $W$, generated using $O(\log n)$ random bits and as much space, with $\Prb[W>u]\lesssim u^{-p}$ and
\begin{equation}\label{eq:onedim}
             \big|\E\cos(tW)-e^{-|t|^p}\big|\le\delta^4/n
                     \qquad (|t|\le\delta^{-1}).
\end{equation}
One can use the usual formula for sampling a symmetric stable random variable~\cite{CMS} and round its absolute value. We give an elementary alternative to also justify the precision needed.

We would like the characteristic function to agree with $e^{-|t|^p}$ on a fine grid. On a finite cyclic group we can simply invert the Fourier transform. To guarantee that the probabilities are nonnegative, we taper the coefficients linearly to zero. Let $d$ be $(\delta/(2n))^{20/p}$ rounded down to a power of two, $l=d^{-4}$ and $m=4l$. For integers $-m/2\le z<m/2$ set
\begin{equation}\label{eq:grid}
     \Prb[Z'=z]=\frac1m\sum_{j=-l}^l
          \left(1-\frac{|j|}{l+1}\right)e^{-|jd|^p}e^{-2\pi\mathrm i jz/m}.
\end{equation}
We briefly verify that these probabilities are nonnegative. For $0<p<2$, a change of variables gives
\[
   |t|^p=c_p'\int_0^\infty (1-\cos(tx))\,x^{-1-p}\,dx ,
\]
where $c_p'>0$ normalizes the integral at $t=1$. The integral converges at both endpoints. Consequently $e^{-|t|^p}$ is a pointwise limit of characteristic functions, by approximating the integral by positive weighted sums. Indeed $\exp(\lambda(\cos(tx)-1))$ is the characteristic function of the sum of a Poisson number of independent uniform signs times $x$, with mean number $\lambda$, as follows by expanding the exponential. Products correspond to independent sums. Replacing $e^{-|jd|^p}$ in~\eqref{eq:grid} by any characteristic function $\E e^{\mathrm i jdY}$ gives
\[
       \frac1{m(l+1)}\E\left|\sum_{j=0}^l
                          e^{\mathrm i j(dY-2\pi z/m)}\right|^2\ge0 .
\]
This proves nonnegativity by taking the limit. Summing over $z$ gives one by orthogonality.

Set $Y=2\pi Z'/(md)$. By the same orthogonality, for integers $|j|\le l$,
\[
             \E e^{\mathrm i jdY}=(1-|j|/(l+1)) e^{-|jd|^p}.
\]
We claim $\Prb[|Y|>u]\lesssim u^{-p}$. It suffices to consider $1\le u\le\pi/d$. Average $1-\cos(jdY)$ over $1\le j\le s=\ceil{2\pi/(du)}$. For $|Y|\ge u$ this average is at least $1/2$, since the absolute value of the average of the exponentials is at most $1/(s|\sin(dY/2)|)\le\pi/(sdu)$. On the other hand, its expectation is at most $(sd)^p+s/(l+1)=O(u^{-p})$. This proves the claim.

For $|t|\le\delta^{-1}$ take the closest grid point $jd$. We have $|j|\le 2d^{-2}<l$. On $|Y|\le d^{-1/2}$ replacing $t$ by $jd$ changes the cosine by at most $\sqrt d$, and the remaining probability is $O(d^{p/2})$. Also $|e^{-|t|^p}-e^{-|jd|^p}|\lesssim d^{\min(1,p)}$. Thus the error in~\eqref{eq:onedim} for $|Y|$ is $O(\sqrt d+d^{p/2}+d^2)$.

For completeness, round the probabilities of the nonzero outcomes down to dyadics with individual loss at most $d^8$, assigning the remaining probability to zero. This can be done by computing each real probability to error at most $d^8/4$, subtracting this error bound, rounding down with mesh $d^8/4$ and taking the maximum with zero. Round $|Y|$ down to a dyadic of mesh $d^2$ in the same way, with error at most $4d^2$. This only decreases the tail probabilities. The additional error is $O(md^8+\delta^{-1}d^2)$, proving~\eqref{eq:onedim} for sufficiently large $K$.

All integers and denominators used here are bounded by a polynomial in $n$ for fixed $p,D$. We can scan the $m$ outcomes and accumulate the rounded probabilities to sample from them. Each probability is a sum of polynomially many explicit real terms. It suffices to compute each to sufficiently small inverse-polynomial error. For example, reduce angles modulo $2\pi$ before applying the Taylor series for the cosine, and compute logarithms by scaling into $[1,2]$ and expanding $\log x$ in powers of $(x-1)/(x+1)$. Exponentials with very negative arguments can be set to zero, and the others evaluated by dividing the argument by a power of two, using the Taylor series and squaring back. The nonzero bases of powers in~\eqref{eq:grid} are bounded above and below by powers of $n$. These computations need only a constant multiple of $\log n$ bits, including guard bits, since the number of operations and the loss in absolute precision are polynomially bounded. No table of probabilities needs to be stored.

\subsection{Approximating the expectation of a product}\label{sec:prg}
Let $B$ be a power of two. For $w\ge1$ and $0<\xi<1$, we can generate $B$ strings $V_1,\ldots,V_B$ of $w$ bits each, with uniform marginals, such that for any complex functions $g_x$ of absolute value at most one,
\begin{equation}\label{eq:prg}
 \left|\E\prod_{x=1}^B g_x(V_x)-\prod_{x=1}^B\E g_x(V_x)\right|\le \xi .
\end{equation}
The number of random bits and the space for computing any one string are $O((w+\log(2B/\xi))^2)$.

For $B=1$ use a uniform string. To double the number of strings, suppose $s$ random bits suffice for half the strings. Generate the first half from a uniform seed $u$ and the second from $u\oplus y$, where $y$ is independent of $u$ and the absolute expectation of every nonconstant parity of $y$ (represented by a sign) is at most $\lambda=\xi/(2B)$, using the final $B$ throughout. For any two bounded functions $g,h$ of these seeds the error from treating the seeds as independent is at most
\[
      \lambda\sum_{\varnothing\ne S\subseteq[s]}|\widehat g(S)\widehat h(S)|\le\lambda.
\]
Indeed, expanding in the orthonormal basis of parities, averaging over $u$ leaves only equal pairs of parities. The last inequality is Cauchy--Schwarz and Parseval. Apply this to the products in the two halves. The errors satisfy $e_{2b}\le2e_b+\lambda$ with $e_1=0$.

To generate $y$, take independent uniform $a,b$ in a binary field of size between $s/\lambda$ and $2s/\lambda$, and let $y_j$ be the first binary coordinate of $ab^j$ for $0\le j<s$. For a nonempty parity the corresponding nonzero polynomial in $b$ vanishes with probability at most $s/|\mathbb F|$, and otherwise the parity is unbiased over $a$. Thus each doubling adds $O(\log(2s/\lambda))$ random bits. Over $\log B$ doublings this gives the stated bound. To evaluate one string follow just the required branch, updating the seed in place.

\subsection{Choosing one entry from each list}
Let $Q$ be a power of two in $[\delta^{-12},2\delta^{-12}]$. For every $(x,j)\in U\times[Q]$ generate a copy $W_{xj}$ of $W$, using pairwise independent strings of random bits indexed by $(x,j)$. We recompute these entries when needed. Independently hash $U$ into $[B]$ using a pairwise independent function $h$, where $B$ is a power of two polynomial in $1/\delta$ to be chosen below. Use~\eqref{eq:prg} with $w=\log Q+1$ and $\xi=\delta^2$. Interpret $V_{h(x)}$ as an index $L_x\in[Q]$ and a sign $\sigma_x$. Finally take four-wise independent uniform signs $\rho_x$ independently of everything else, and set
\[
                              Z_x=\rho_x\sigma_x W_{xL_x}.
\]
The extra signs ensure four-wise independence of the signs even conditioned on all the lists and choices. The lists, $h$ and the $\rho_x$'s need $O(\log n)$ random bits altogether. The choice of the $V_i$'s uses $O(\log^2 K)$ bits. This also bounds the required working space.

Fix a frequency vector $v$ as in Lemma~\ref{lem:rows} and let $a_x=v_x/\norm v_p$, so $\sum_x a_x^p=1$. The probability that any $a_x |Z_x|$ exceeds $u$ is $O(u^{-p})$, and integrating the tail bound gives
\begin{equation}\label{eq:trunctail}
 \sum_x\E[(a_x |Z_x|)^2\ind_{\{a_x |Z_x|\le u\}}]\lesssim u^{2-p}.
\end{equation}
As the signs are pairwise independent even given the magnitudes, the left hand side is the second moment of the truncated signed sum. This proves~\eqref{eq:tail} by Markov's inequality. For $p<1$ the analogous sum of truncated first moments is $O(u^{1-p})$, giving the absolute sum bound as well.

\subsection{The characteristic function}
Fix $|t|\le K^D\le\delta^{-1}$ and denote $c_x=|t|a_x$. First suppose we replace the choice of the indices and signs from the strings $V_{h(x)}$ by fully independent choices for each $x$. We claim that this changes the characteristic function by at most $O(\delta^2)$.

Let $\theta=\delta^{10/(2-p)}$ and keep an element $x$ if $c_x W_{xj}>\theta$ for at least one $j$. The expected number of elements kept is at most
\[
                  C Q\theta^{-p}\sum_x c_x^p\le C Q\theta^{-p}\delta^{-2}.
\]
Thus for some $P=\poly(1/\delta)$ we keep more than $P$ elements with probability at most $\delta^2$. Take $B$ to be the first power of two at least $P^2/\delta^2$. Except with probability at most $2\delta^2$, all the elements kept are mapped to distinct positions by $h$, since the choice of which elements to keep is independent of $h$.

Under either way of choosing the entries, omitting all the other elements changes the characteristic function by at most $O(\delta^4)$. Indeed, by the independent choice of the $\rho_x$'s and~\eqref{eq:trunctail}, the expected square of the omitted part of the exponent, in absolute value, is at most
\[
       \sum_x\E[(c_x W_{xL_x})^2\ind_{\{c_x W_{xL_x}\le\theta\}}]
               \lesssim |t|^p\theta^{2-p}\le\delta^8.
\]
Use $|e^{\mathrm i u}-e^{\mathrm i v}|\le|u-v|$. Now fix the lists, $h$ and the $\rho_x$'s. If the kept elements have distinct images, the remaining exponential is a product of functions of distinct strings $V_i$, each of absolute value one. Apply~\eqref{eq:prg}, and bound the error on the exceptional event by two. This proves the claim.

With independent choices of indices and signs, the characteristic function conditional on the lists is $\prod_x A_x$, where
\[
       A_x=\frac1Q\sum_{j=1}^Q\cos(c_xW_{xj}).
\]
We would be done if these averages were independent. In fact, it suffices that they are uncorrelated and that their variances are small \emph{in sum}. Write $\mu_x=\E A_x$ and $e_x=A_x-\mu_x$. By pairwise independence of the list entries,
\[
       \sum_x\E e_x^2\le\frac2Q\sum_x(1-\mu_x)
                \lesssim\frac{|t|^p}Q\lesssim\delta^{10}.
\]
Here we used $(1-\cos y)^2\le 2(1-\cos y)$ and $\E[1-\cos(c_xW)]\lesssim c_x^p$, by truncating at $c_xW=1$ as in~\eqref{eq:trunctail}.

There are $O(\delta^{-2})$ indices for which $\mu_x<1/2$. Replacing these factors by their means changes the product in expected absolute value by at most $\sum_{\mu_x<1/2}\E|e_x|=O(\delta^4)$, by Cauchy--Schwarz. For all other indices let $u_x=e_x/\mu_x$. Both $\E\sum_x u_x^2$ and $\E(\sum_x u_x)^2$ over these indices are $O(\delta^{10})$, the latter by pairwise uncorrelatedness. Except with probability $O(\delta^{10})$ all $|u_x|\le1/2$. In this case
\[
      \left|\ln\prod_x A_x-\ln\prod_x\mu_x\right|
          \le \left|\sum_x u_x\right|+2\sum_x u_x^2
\]
over the remaining indices. As both products are in $(0,1]$, this also bounds their absolute difference. On the exceptional event bound the difference by two. Altogether $\E|\prod_x A_x-\prod_x\mu_x|=O(\delta^4)$. Finally,~\eqref{eq:onedim} and a telescoping sum over the at most $n$ nonzero coordinates show that $\prod_x\mu_x$ differs from $\prod_x e^{-c_x^p}=e^{-|t|^p}$ by at most $\delta^4$. This proves~\eqref{eq:char}.

To obtain~\eqref{eq:small} for $u\ge K^{-D}$, use the identity
\[
        \left(\frac{\sin(y/(2u))}{y/(2u)}\right)^2
             =\int_{-1}^1 (1-|s|)e^{\mathrm i sy/u}\,ds .
\]
The left hand side is nonnegative and bounded below by a positive constant for $|y|\le u$. Substitute $y=X/m$ in the notation of Lemma~\ref{lem:rows} and take expectations. By~\eqref{eq:char} the right hand side is at most $\int_{-1}^1 e^{-|s/u|^p}\,ds+K^{-D}=O(u+K^{-D})$. For smaller $u$ use monotonicity. This completes the proof of Lemma~\ref{lem:rows}.

\section{The changes in the random sums}\label{sec:pilotproof}
We prove Lemma~\ref{lem:pilot}. Recall that we want to bound the number of disjoint intervals over which one of the sums changes substantially, and to show that every interval of large norm contains such a change. For the first claim we analyze one sum at a time. For the second claim we use the independence between the $R$ sums.

\begin{proof}
Consider first one of the $R$ sums, say $P^1_t=\sum_x Z_x f_x(t)$. Let $W=\sum_x |Z_x|^2 f_x^2$. By~\eqref{eq:tail} applied to single elements, the probability that some $|Z_x|f_x$ exceeds $uM$ is $O(u^{-p})$. Integrating the same bound up to $uM$, the expected sum of squares of the terms smaller than $uM$ is $O((uM)^{2-p}\sum_x f_x^p)$. Thus $\Prb[W>u^2M^2]\lesssim u^{-p}$.

Condition on the absolute values and assume $W>0$. Instead of measuring time by the number of elements in the prefix, measure it by
\[
             q(t)=\frac1W\sum_x |Z_x|^2 f_x f_x(t).
\]
This quantity increases from zero to one. We chose it so that $\sum_x |Z_x|^2(f_x(t)-f_x(s))^2\le W(q(t)-q(s))$ for $s\le t$. Expanding the fourth power and using four-wise independence of the signs,
\[
 \E\left[|P^1_t-P^1_s|^4\,\middle|\, |Z|\right]\le 3W^2(q(t)-q(s))^2.
\]
Interpolate $P^1_t/\sqrt W$ linearly in $q(t)$, identifying equal times. The last bound, after dividing by $W^2$, holds up to a constant also for arbitrary points of $[0,1]$. Indeed, within one linear piece this follows by scaling, and in general we split at the two partial pieces and use the triangle inequality in $L_4$.

On the grid of multiples of $2^{-j}$, the probability that any two consecutive values differ by more than $B2^{-j/8}$ is $O(B^{-4}2^{-j/2})$, by a union bound over $2^j$ pairs. Summing over $j\ge0$ gives $O(B^{-4})$. Otherwise, if two points are at distance between $2^{-j-1}$ and $2^{-j}$, round them down to this grid and then approximate them by successively finer grids. Their values differ by at most $O(B\sum_{\ell\ge j}2^{-\ell/8})=O(B2^{-j/8})$. Consequently, except with arbitrarily small constant probability,
\[
             |P^1_t-P^1_s|\lesssim M|q(t)-q(s)|^{1/8}
\]
simultaneously for all $s,t$. The case $W=0$ is immediate. This proves the upper bounds of (a), as the changes in $q$ over disjoint intervals sum to at most one, and there are only constantly many sums. The lower bound at the end follows from~\eqref{eq:small}.

For (b), fix a power of two $a$ and write $u=a^{1-\eta}$. We could apply~\eqref{eq:small} to every interval of norm at least $Mu$, but a union bound over all $n^2$ intervals would be too expensive. Instead, consider the quantity $\mu(t)$ defined for the analysis by
\[
       \mu(t)=\frac{1}{M^p}\sum_{x:f_x>0}f_x^{p-1}f_x(t).
\]
As $\norm{f_{(s,t]}}_p^p\le M^p(\mu(t)-\mu(s))$, two times with values of $\mu$ in the same interval of length $(u/8)^p$ have frequency vectors at distance at most $Mu/8$. Partition $[0,1]$ into such intervals and keep the first and last times in each nonempty part. Any interval of norm at least $Mu$ contains an interval with both endpoints kept and norm at least $Mu/2$, by moving its endpoints inwards.

For each such pair, the probability that all $R$ sums change by at most $20aM$ is at most $(C a^\eta)^R$, by~\eqref{eq:small}. There are $O(u^{-2p})$ pairs. Take $R\eta>2p+2$ and sum over sufficiently small powers of two down to the required precision. For larger $a$ increase the constant in (b), and for intermediate values round $a$ up. For the version for $0<p<1$ used in Section~\ref{sec:below}, we only need (b) for prefixes. In this case just keep the first prefix of norm at least $Mu$ if it exists. Every longer prefix contains this one, so one application of~\eqref{eq:small} per scale suffices. The constants can be chosen so the total failure probability is at most $0.02$.
\end{proof}

\clearpage
\section{Approximately counting the occurrences of an element}\label{sec:tracker}
We prove Lemma~\ref{lem:tracker}. Recall that we produce a single list of estimates. We only have to guarantee a small expected squared error for each fixed element, but we are not told in advance which element we are going to ask about. We will use the idea of gradually increasing the number of bits used to identify an element, as in the algorithm of Braverman et al.~\cite{BKSV}.

\subsection{Guessing the error we can afford}
Denote
\[
       D=\max\{1,(F_p/N)^{1/p}\},\quad m=N/T^2,\quad z=\log(2+V/N).
\]
For $T=1$ store the entire histogram as in Section~\ref{sec:encoding}. For $T>N$ we can return zero for every element. Otherwise, try all guesses $a=1,2,4,\ldots$ for $D$ for which $B:=Ta\le N$. For one such guess denote
\[
        L=N/B,\qquad m_a=N/B^2=m/a^2,\qquad
        0<\lambda\le\min\{1/100,(p-2)/(32p)\},
\]
where $\lambda$ is a fixed rational. All sums over stages, scales and guesses in this appendix are over powers of two. For each guess we maintain a list of elements for which we count all occurrences after the element is added to the list. We never delete an element from this list, or reset its counter if we try to add it again.

\begin{lemma}\label{lem:oneguess}
For each guess there is an algorithm using
\begin{equation}\label{eq:cost}
      O\left(m a^{-\lambda}(1+z+\log a)+\log^{O(1)}n\right)
\end{equation}
bits of space with the following guarantee. Suppose $a\ge D$. If $f_x\ge C_* B$, then with probability at least $15/16$ we add $x$ to the list by its $C_* B$-th occurrence, where $C_*$ is a sufficiently large integer constant.
\end{lemma}

Why do we only need a constant probability of success in Lemma~\ref{lem:oneguess}? Suppose we miss the first $C_*B$ occurrences of $x$ for one guess. We get another chance to find it by its $2C_*B$-th occurrence for the next guess, and so on. To deduce Lemma~\ref{lem:tracker}, use independent randomness for the different guesses and take the largest count obtained for each element. The space bounds sum to $O(mz+\log^{O(1)}n)$. Let $a_0$ be the smallest power of two at least $D$. Then
\[
        \Prb[f_x-g_x>C_* T a_0 2^j]\le16^{-(j+1)}
             \qquad(j\ge0).
\]
Indeed, either the event is impossible, or all guesses $a_0,2a_0,\ldots,2^ja_0$ were used and failed for $x$. Thus the expected squared error is at most
$(C_*Ta_0)^2(1+\sum_{j\ge0}4^{j+1}16^{-(j+1)})=O(T^2D^2)$. In particular we never have to decide which guess is correct.

\subsection{What if we could afford a word per counter?}\label{sec:words}
Suppose we are willing to pay $O(\log n)$ bits for the name of each element we follow. We give a simple algorithm for one guess $a$ using $O(m a^{-\lambda}+\log n)$ words. It will be useful to see why this algorithm works even when the occurrences of the element we are looking for are arbitrarily spaced.

Independently sample each position with probability $1/B$. Whenever we sample an occurrence of an element $y$ we start a new counter for $y$, even if we already have one. Each counter starts at stage one. At stage $u$, for $u=1,2,4,\ldots,B/2$, it waits for $u$ more copies of $y$, and then moves to stage $2u$. Upon reaching stage $B$ we add $y$ to our final list. Thus a counter which is never discarded will reach stage $u$ upon seeing its $u$-th copy of $y$, including the one we sampled.

How many counters can reach stage $u$? Assume, as we may for the analysis, that $a\ge D$. Denote the total number of appearances of elements of frequency at least $u/2$ by $H(u)$. We will use
\begin{equation}\label{eq:interpolation}
 H(u)\lesssim N\min\{1,a^p u^{1-p}\}
            \lesssim N a^{2-4\lambda}u^{-1-8\lambda}.
\end{equation}
The first inequality follows by bounding the number of appearances by the length and by $(2/u)^{p-1}F_p$, respectively. For the second, raise $a^p u^{1-p}$ to the power $(1+8\lambda)/(p-1)$ and use $p(1+8\lambda)/(p-1)\le2-4\lambda$. Here we use $p>2$.
In the absence of space restrictions, the expected number of counters ever entering stage $u$ is at most $H(u)/B$. In particular, we can afford to keep fewer counters at the later stages.

For a sufficiently large integer $C_2$ denote
\begin{equation}\label{eq:capacity}
                       M_u=\ceil{C_2 m a^{-\lambda}u^{-\lambda}}+C_2.
\end{equation}
Whenever there are more than $M_u$ counters waiting at stage $u$, discard the one that entered the stage first. Also allow at most $M_B$ elements in the final list. These bounds sum to $O(m a^{-\lambda}+\log n)$. By~\eqref{eq:interpolation} the probability of more than $M_B$ requests to enter the final list is at most $H(B)/(BM_B)=O(1/C_2)$.

Fix $x$ with at least $C_*B$ occurrences. We would like one of its first $(C_*-1)B$ occurrences to be sampled and its counter to survive. The probability that none is sampled is at most $e^{-(C_*-1)}$. Fix one such occurrence and suppose we sample it. If we discard its counter at stage $u$, at least $M_u$ other counters must have entered this stage between this occurrence and the $2u$-th subsequent occurrence of $x$. Count these entries in the execution with unlimited space. Their distribution is unaffected by conditioning on sampling this occurrence, since each other counter depends only on whether its own starting position was sampled.

Now sum over the possible starting occurrences of $x$. Each entry to stage $u$ falls in at most $2u+1$ of the intervals we have just described. Thus the expected number of sampled occurrences of $x$ among the first $(C_*-1)B$ whose counters we discard is at most
\[
             \frac1B\sum_{u<B}\frac{2u+1}{M_u}\cdot\frac{H(u)}B
                \lesssim \frac{a^{-3\lambda}}{C_2}\sum_{u<B}u^{-7\lambda}
                =O(1/C_2).
\]
Here the first factor of $1/B$ is the probability of sampling the starting occurrence itself. Taking $C_*$ and $C_2$ large enough gives the success probability of Lemma~\ref{lem:oneguess}. Summing the space over the guesses gives $O(m+\log^2 n)$ words. Using this bound in Section~\ref{sec:est} in place of Lemma~\ref{lem:tracker} gives $O(n^{1-2/p}/\eps^2)$ words, as claimed.

In particular, we never had to argue that the probability of running out of space at any particular time is small. We only bounded the number of opportunities for finding $x$ which we lose this way. We will use the same argument when we cannot afford to remember the elements themselves.

\subsection{How can we avoid storing the names?}
We would like to store only a short prefix of a hash value of each sampled element. This creates a problem which we did not have before. If we keep a prefix for too long, we are likely to see it again even if the element never reappears. Also, if we see the same element many times in a short interval, it is wasteful to start many different counters for it. We will sample the element only once in this interval, with a correspondingly larger probability.

Suppose $x$ appears in groups of $s$ consecutive copies, for some $s$ dividing $B$. Among the first $B$ copies we now have only $B/s$ different groups to sample. At sampling probability $1/B$ per position we expect $m_a$ samples in an interval of length $L=N/B$. We can increase the sampling probability to $s/B$ if we decrease the length of the interval to $L/s$. We decrease it further to $L/s^2$, so that the costs for different $s$ sum to $O(m_a)$. We will show that this works even when there is no regularity whatsoever in the appearances of $x$.

More precisely, we try to find $s$ occurrences of the same element in an interval of length $L/s^2$, for all powers of two $1\le s\le B$. We allow ourselves an extra factor of $s^\lambda$ in the sampling probability. The more occurrences we find, the longer we can afford to remember the element. We start by giving the precise algorithm. We then bound how many elements can reach each stage, and finally show that for a fixed $x$ there are many opportunities to successfully add it to the list.

\paragraph{Starting to follow an element.}
For each $s$ partition the stream into consecutive intervals of length
\[
                           W_s=\max\{1,L/s^2\},
\]
with the last interval possibly shorter. These partitions are nested, and an interval at one scale consists of at most four intervals at the next scale. We refer to an interval together with its scale as $v=(s,w)$. If $W_s<s$, no interval of this scale can have $s$ copies of any element and we ignore the scale.

For $s<B$ each such interval gets a hash function $h_v$ mapping elements to sufficiently long uniform binary strings. Within one interval we use three-wise independence on the elements. We choose the seeds for different intervals, including intervals at different scales, pairwise independently. In particular, any two different intervals have independent hash functions. The seed for this entire choice takes $O(\log n)$ bits, as we use pairwise independence on the polynomially many pairs $(s,w)$.

For each power of two $u$ with $s\le u<B$ we will use a prefix of the string with range of size
\[
                          R_u=C_0\max\{L,B\}u^{12},
\]
where $C_0$ is a sufficiently large power of two. In $v$ we sample an element if a specified number of initial bits of its string are all zero, with probability
\[
                    q_s=\min\{1,s^{1+\lambda}/B\}
                         \quad\text{rounded up to a power of two}.
\]
This test is determined by the prefix of range $R_s$. Thus all occurrences of a particular element within $v$ are either sampled together or not sampled at all. We store the different sampled prefixes and their counts, capped at $s$. At the end of $v$, for every prefix which occurred at least $s$ times, we start following one candidate at stage $s$. The candidate consists of the prefix and the identity of the interval $v$ in which we started following it. We explain below how to store these succinctly.

For $s=B$ we simply count the elements of the current interval exactly and add an element to the final list as soon as we see its $B$-th appearance within the interval. This case is needed only if $W_B\ge B$.

\paragraph{Following a candidate.}
At stage $u$ the candidate waits for $u$ more occurrences of its prefix of range $R_u$, always using the hash function $h_v$ of its \emph{original} interval. On the $u$-th match, look at the actual element that just arrived. If $2u<B$, use its longer prefix of range $R_{2u}$ and continue following it at stage $2u$. If $2u=B$, add the actual element to the final list. In particular, we can follow a candidate without knowing which element we are following. A collision can make us start counting the wrong element, but the count we keep for that element is still a lower bound on its actual frequency.

We wait at stage $u$ for between $J_u$ and $2J_u$ subsequent updates, where
\[
                       J_u=\ceil{C_1 L u^{1+\lambda}} .
\]
More precisely, partition time into intervals of length $J_u$ and discard each candidate at the end of the interval \emph{following} the one in which it entered stage $u$, unless it has already left the stage. We do this to avoid storing a timestamp for each candidate. The constant $C_1$ is chosen sufficiently large before choosing $C_0$.

\paragraph{What to do when we run out of space.}
We use the same $M_u$ as in~\eqref{eq:capacity}, choosing $C_2$ last. At scale $u<B$ we keep at most $M_u$ different sampled prefixes in the current interval. If this number is exceeded we ignore the whole interval at this scale. Independently of this restriction, we keep at most $2M_u$ candidates in stage $u$ altogether, including those started at smaller scales. Number the entries into this stage in order, breaking ties arbitrarily, and divide them into batches of $M_u$ entries each. When a new batch starts, discard all candidates except for those of the immediately preceding batch. In particular, before discarding a candidate for lack of space, at least $M_u$ other candidates must have entered the stage since it entered. At most $M_B$ different elements are added to the final list. If it is full we ignore further requests to add new elements.

On an update, first count it for elements already in the final list. Then process stages in decreasing order, and finally process the current intervals. Thus an element or candidate added on this update starts counting only from the next update. Partial intervals are finished at the end of the stream.

\subsection{How many candidates reach a given stage?}\label{sec:admissions}
As before, assume $a\ge D$ and denote by $H(u)$ the number of appearances of elements of frequency at least $u/2$. Recall the bound on $H(u)$ in~\eqref{eq:interpolation}.

Consider running the algorithm with no space restrictions, still discarding candidates that have waited too long. Denote by $A_u$ the total number of entries to stage $u$ over the entire stream, including candidates starting at $u$. For $u=B$, count all requests to add an element to the final list, including repeated requests. Every actual entry is also counted in this execution. In addition, whether a particular candidate reaches a given stage in this execution depends only on the hash function of its original interval. Both facts use that the rule for how long to wait depends only on the update number and the stage.

\begin{lemma}\label{lem:admissions}
For every power of two $u\le B$,
\begin{equation}\label{eq:admissions}
                    \E A_u\lesssim (N/B)a^{2-4\lambda}u^{-1-6\lambda}.
\end{equation}
Moreover, we can give a bound $P_{v,u}$ for the expected contribution of each starting interval $v$, summing to the same bound up to a constant. For any fixed element $x$, even conditioned on sampling $x$ in $v$, the expected contribution from $v$ of candidates whose starting prefix differs from that of $x$ is at most $P_{v,u}$.
\end{lemma}
\begin{proof}
Fix a starting scale $s\le u$, $s<B$, with $W_s\ge s$. For each interval $v$ of this scale, let $I_v$ consist of the interval itself and the following $C_3 L u^{1+\lambda}$ updates, or the remainder of the stream if shorter. Choose $C_3$ large enough to cover the sum of $2J_t$ over all powers of two $t\le u$. Each update is in $O(s^2u^{1+\lambda})$ of these enlarged intervals for fixed $s$, as their starting points are $L/s^2$ updates apart.

For a candidate starting in $v$ to enter stage $u>s$, it must have had $u/2$ matches of its prefix of range $R_{u/2}$ within $I_v$. If $u=s$, use the $s$ matches of the starting prefix within $v$ itself. We distinguish three cases according to the elements supplying these matches.

\begin{enumerate}[label=(\roman*)]
\item At least two different elements supply the matches. They have the same prefix of range $R_{\max\{s,u/2\}}$, and are sampled. For any fixed pair this has probability $q_s/R_{\max\{s,u/2\}}$. Any such pair accounts for at most one candidate from $v$, as we start following each prefix at most once. The expected contribution, summed over intervals and starting scales, is therefore at most
\[
 C\sum_{s\le u}\frac{Ns^2}{L}\cdot\frac{s^{1+\lambda}}{B}\cdot
            \frac{L^2u^{2+2\lambda}}{L u^{12}}
              \lesssim (N/B)u^{-7+3\lambda}.
\]
Here we used that there are at most $2Ns^2/L$ intervals of this scale and at most $|I_v|^2$ pairs per interval.

\item A single element $y$ supplies the matches, and occurs at least $s$ times in $v$. Its frequency is at least $u/2$. There are at most $H(u)/s$ such pairs $(v,y)$, each contributing with probability at most $q_s$.

\item A single element $y$ supplies the matches, but occurs fewer than $s$ times in $v$. This includes the possibility that $y$ first appears after $v$. As all prefixes extend the starting prefix, some other element in $v$ has to have the same prefix of range $R_s$ as $y$. There are $O(s^2u^\lambda H(u))$ possible pairs $(v,y)$, since each such $y$ occurs at least $u/2$ times in $I_v$ and we bounded the number of these intervals containing any given update. For each pair, the probability of sampling $y$ and having such a collision is at most $q_s W_s/R_s\le q_s/(C_0 s^{14})$.
\end{enumerate}
Summing (ii) and (iii) over powers of two $s\le u$ gives $O(H(u)u^\lambda/B)$. If $s=B=u$, the number of direct requests is at most $H(B)/B$. Together with~\eqref{eq:interpolation} this proves~\eqref{eq:admissions}.

For $P_{v,u}$ simply use the same bounds before summing over $v$, counting the eligible pairs separately for each $v$. If the starting prefix differs from that of $x$, all the elements we used as witnesses are different from $x$. By three-wise independence, the bounds on the probabilities involving one or two of these elements still hold conditioned on sampling $x$.
\end{proof}

\subsection{Why do we find a fixed element?}\label{sec:survive}
Fix $x$ with $f_x\ge C_*B$. Recall that we have to start counting it by its $C_*B$-th occurrence. In Section~\ref{sec:words} we considered each of the first $(C_*-1)B$ occurrences of $x$ as an opportunity to start following $x$. Here one sample may serve many occurrences, and the same occurrence may be sampled at several scales. We assign each occurrence to just one scale, and give an interval weight equal to the number of occurrences assigned to it.

\paragraph{Choosing a scale for each occurrence.}
Consider the prefix ending at the $(C_*-2)B$-th occurrence of $x$. If some interval of scale $B$ already contains $B$ copies of $x$ in this prefix, we request to add $x$ directly. In this case we only have to check that there is room in the final list.

Otherwise, assign every occurrence of $x$ in the prefix to the largest power of two $s<B$ for which the interval of scale $s$ containing this occurrence has at least $s$ copies of $x$ within the prefix. Such a scale always exists, as we can take $s=1$. Denote the resulting weight of $v$ by $w_v$. We claim that
\[
                                w_v\le 8s .
\]
Indeed, $v$ contains at most four intervals of scale $2s$, and from each of these we can get fewer than $2s$ occurrences, as otherwise these occurrences would have been assigned to a scale at least $2s$.

Ignore the one interval at each scale which may extend beyond the prefix. This loses at most $8\sum_{s<B}s\le8B$ weight. We are left with complete intervals of total weight at least $(C_*-10)B$. If $x$ is sampled in any of these intervals of positive weight, we have enough copies to start following it. If we keep following $x$, fewer than $B$ additional occurrences suffice to add it to the final list, as $s+2s+\ldots+B/2<B$.

\paragraph{How long do we have to wait?}
For any such interval $v$ of scale $s$ and $s\le u<B$, let $I(v,u)$ run from the last update of $v$ through the $2u$-th subsequent copy of $x$. Include the last update of $v$ to allow for simultaneous entries. These copies exist by our choice of the prefix. At any time $t$,
\begin{equation}\label{eq:cover}
                 \sum_{v:\,t\in I(v,u)} w_v\lesssim u\log(2u).
\end{equation}
Indeed, at one scale $s$ the numbers of copies of $x$ seen by the ends of consecutive intervals of positive weight differ by at least $s$. Thus $t$ is in at most $2+2u/s$ such intervals $I(v,u)$ at this scale. Each has weight at most $8s$ and there are $1+\log u$ possible scales.

Discard an interval $v$ if, for any $u$ as above, the number of subsequent updates in $I(v,u)$ exceeds $J_u$. Summing~\eqref{eq:cover} over all times, we see that the total weight discarded is at most
\[
            \sum_{u<B}\frac{C Nu\log(2u)}{C_1 L u^{1+\lambda}}
                        \lesssim B/C_1.
\]
Here and in the remainder of this section the sums over stages are over powers of two. Denote the remaining intervals of positive weight by $\mathcal V$ and their total weight by $W$. For every $v\in\mathcal V$, as long as we follow $x$ correctly we have enough time at every stage $u$, since reaching and finishing this stage takes at most $s+2s+\ldots+u<2u$ subsequent copies of $x$.

\paragraph{How much weight do we sample?}
Let $X_v$ denote the indicator of sampling $x$ in $v$, and write $s(v)$ for its scale. The random variable
\[
                     Z=\sum_{v\in\mathcal V} w_v X_v/q_{s(v)}
\]
has expectation $W$ and variance at most $8BW$, by pairwise independence of the hash functions of the intervals and $w_v/q_{s(v)}\le 8B$. Choose $C_*$ sufficiently large so that $\Prb[Z<W/2]\le1/100$.

\paragraph{What can go wrong after sampling?}
Fix $v\in\mathcal V$ of scale $s$ and condition only on $X_v=1$.
\begin{enumerate}[label=(\alph*)]
\item We may ignore $v$ because too many different prefixes were sampled. The conditional expected number of different sampled prefixes is at most
$1+q_s W_s\le1+2m_a s^{-1+\lambda}$. Thus the probability of this event is $O(1/C_2)$.
\item We may follow the wrong element. It suffices to forbid, for each $s\le u<B$, any element other than $x$ in $I(v,u)$ having the same prefix of range $R_u$ as $x$ under $h_v$. The conditional probability of such a collision is at most $\sum_{u\ge s}(J_u+1)/R_u=O(C_1/C_0)$. A collision in $v$ itself does not prevent us from starting to follow the correct prefix, since $x$ occurs at least $s$ times there.
\item We may discard the candidate at stage $u$ because we run out of space. If until then we have followed $x$ correctly, at least $M_u$ other entries to stage $u$ must have occurred during $I(v,u)$. We count them in the execution without space restrictions of Lemma~\ref{lem:admissions}.
\end{enumerate}

For (c) we bound the sum of the conditional probabilities over all $v$, weighted by $w_v$. An entry originating in an interval other than $v$ has the same probability of occurring at any given time after conditioning on $X_v=1$, since it only depends on its own hash function. By~\eqref{eq:cover}, one such entry can therefore be charged a total weight of at most $Cu\log(2u)$. For entries originating in $v$ itself we have to use the second part of Lemma~\ref{lem:admissions}. They contribute at most $w_v P_{v,u}\le 8uP_{v,u}$. Dividing by $M_u$ and summing over $u$, the total weighted bound for (c) is at most
\begin{align*}
 \sum_{u<B}\frac{Cu\log(2u)}{M_u}
             \left(\E A_u+\sum_v P_{v,u}\right)
 &\lesssim\frac1{C_2}
       \sum_{u<B}\frac{u\log(2u)(N/B)a^{2-4\lambda}u^{-1-6\lambda}}
                            {m a^{-\lambda}u^{-\lambda}}\\
 &\lesssim\frac{B}{C_2}\sum_{u<B}u^{-5\lambda}\log(2u)
 \lesssim B/C_2 .
\end{align*}
The reason we can use pairwise independence between intervals is that in this argument we never condition on having successfully reached any of the earlier stages.

Consequently the expected contribution to $Z$ of sampled intervals lost to (a)--(c) is at most $O((1/C_2+C_1/C_0)W+B/C_2)$. Indeed, the sampling probability cancels the factor $1/q_{s(v)}$ in the definition of $Z$. Taking $C_1$ sufficiently large, then $C_0$ and finally $C_2$, the probability of losing weight at least $W/2$ is at most $1/100$. Finally, by Lemma~\ref{lem:admissions},
\[
                \Prb[A_B>M_B]\lesssim a^{-3\lambda}B^{-5\lambda}/C_2
                        \le 1/100
\]
for sufficiently large $C_2$. This also handles the case of a direct request at scale $B$. Outside of these exceptional events we add $x$ to the list in time. The total failure probability is smaller than $1/16$.

\subsection{How many bits does a candidate take?}\label{sec:bit}
It remains to prove~\eqref{eq:cost}. Even for a single guess, using a word per candidate at the first stage would be too expensive. We explain how to store the information needed at each stage using the multiset encoding of Section~\ref{sec:encoding}.

In the current interval of scale $s<B$, the prefixes we store have $q_s R_s$ possible values, as we know the required initial bits are zero. Thus the range has size at most $C(m_a+1)s^{14}$ since $\max(L,B)/B=\max(m_a,1)$. The count takes $O(\log(2s))$ bits. Similarly, at stage $u$ a candidate started at scale $s\le u$ has at most $q_s R_u\le C(m_a+1)u^{14}$ possible prefixes.

To interpret this prefix we need to know the original interval $v$. The scale $s$ is at most $u$, and the beginning of the interval was at most $C L u^{1+\lambda}$ updates ago, by the bounds on the waiting times. For a given $s$ such an interval has nominal length $L/s^2$, so there are at most $O(u^4)$ possibilities. We can store its number modulo a power of two larger than this bound, and recover its actual number, and hence $h_v$, from the current time. For the two rules for discarding candidates, it suffices to store two additional bits per candidate. One gives the parity of the time interval of length $J_u$ in which it entered the stage, and the other the parity of its batch of $M_u$ entries. We maintain the corresponding global counters once per stage. This is why we used two batches instead of always discarding the oldest candidate.

Combining the scale, interval and prefix gives a range of size at most $C(m_a+1)u^{20}$. The count and remaining information take $O(\log(2u))$ bits per candidate. There are at most $2M_u$ candidates. As $m_a\le m a^{-\lambda}$, the multiset encoding for the stage and the current interval takes
\[
                O\left((m a^{-\lambda}u^{-\lambda}+1)\log(2u)\right)
\]
bits, in addition to $O(\log n)$ bits of bookkeeping. Indeed the ratio of the range size to $M_u$ is polynomial in $u$. We may scan and rewrite the lists in processing each update, resolving simultaneous entries in any fixed order.

The final list contains at most $M_B$ elements from $[V]$, and the sum of their counts is at most $N$. The counts of $h$ elements with total at most $N$ take $O(h\log(2+N/h))$ bits by the same concavity argument. Since $N=mT^2$, storing the names and the counts takes
\[
  O\left((m a^{-\lambda}B^{-\lambda}+1)
                (1+z+\log T+\log a+\log B)\right)
\]
bits. The exact histogram at scale $B$, when needed, has at most $L/B^2=m_a/B$ updates and satisfies the same bound. Finally $B^{-\lambda}\log B=O(1)$ and $\sum_u u^{-\lambda}\log(2u)=O(1)$. This proves~\eqref{eq:cost}, completing the proof of Lemma~\ref{lem:oneguess} and hence of Lemma~\ref{lem:tracker}.

\clearpage
\section{The lower bound for \texorpdfstring{$p>2$}{p > 2}}\label{sec:largelb}
For completeness we prove the lower bound of Woodruff and Zhou~\cite{WZ}, with $n$ denoting the length bound on the stream. The idea is the same as in the motivation for our algorithm. If the referee adds $h=\lfloor n^{1/p}\rfloor$ copies of an element, a difference of order $\eps n^{1/p}$ in its original frequency should be detectable. We use $t=\Theta(\eps n^{1/p})$ players, each of whom can add a single copy of the element.

As in Exam Disjointness~\cite{BZ}, only after the players finish speaking does a referee ask whether a particular element appears in all their sets. We first prove the following communication lemma.

\begin{lemma}\label{lem:and}
Each of $t$ players has one bit and independent private randomness. They speak once each, in order, seeing the previous messages. Denote the transcript distributions on $0^t,e_i,1^t$ by $P_0,P_i,Q$, respectively, where $e_i$ has a single one in position $i$. If $P_0,Q$ have total variation distance at least $1/3$, then $\sum_{i=1}^t \mathsf h^2(P_0,P_i)=\Omega(1)$, where
\[
           \mathsf h^2(P,Q)=1-\sum_z\sqrt{P(z)Q(z)}
              =\frac12\sum_z(\sqrt{P(z)}-\sqrt{Q(z)})^2.
\]
\end{lemma}
\begin{proof}
For a prefix $z$ of $i-1$ messages let $d_i(z)$ be the squared Hellinger distance between the two distributions of the next message for the two possible bits of player $i$. Only this player changes its rule between $P_0$ and $P_i$. Thus $\mathsf h^2(P_0,P_i)=\sum_z P_0(z)d_i(z)$, where $P_0(z)$ is the probability of the prefix.

In comparing $P_0$ and $Q$, the contribution of the same prefix would be $\sqrt{P_0(z)Q(z)}d_i(z)$. To keep this coefficient small, stop the transcript at the first prefix for which $Q(z)>4P_0(z)$. Denote the two stopped distributions by $P'_0,Q'$. Expanding the definition one message at a time gives
\[
 \mathsf h^2(P'_0,Q')=\sum_{i=1}^t\sum_{\substack{|z|=i-1\\z\ {\rm not\ stopped}}}
                  \sqrt{P_0(z)Q(z)}\,d_i(z)
             \le 2\sum_{i=1}^t \mathsf h^2(P_0,P_i).
\]
Indeed, replacing a prefix by its children in the sum of square roots decreases the sum by exactly the corresponding summand.

Write $d=\mathsf h^2(P'_0,Q')$. The probability under $Q$ of stopping due to the inequality is at most $8d$, since at such a prefix $(\sqrt{Q(z)}-\sqrt{P_0(z)})^2\ge Q(z)/4$. Under $P_0$ it is at most $2d$. The total variation distance of the stopped distributions is at most $\sqrt{2d}$ by Cauchy--Schwarz. Thus the original distance is at most $\sqrt{2d}+10d$, which proves the lemma.
\end{proof}

Let $m=\lfloor n/4\rfloor$, $h=\lfloor n^{1/p}\rfloor$ and $t=\ceil{C\eps n^{1/p}}$, for a sufficiently large $C$ and then a sufficiently small $c_p$ in the assumption $\eps\le c_p$. Assign each of $m$ elements independently to one of $t$ players uniformly at random. Denote the assignments by $J=(J_1,\ldots,J_m)$. Independently choose $m$ fair bits $X=(X_1,\ldots,X_m)$. Player $i$ inserts, in increasing order, the elements assigned to it whose bit is one. Each player sends the current state of the algorithm and the length of its part. Denote the transcript by $\Pi$.

Fix $x$ and all assignments except $J_x$. Compare the experiments in which no one inserts $x$ and in which everyone inserts $x$. The referee can distinguish them by appending $h$ copies of $x$. Indeed, given the previous length $\ell$, the two answers are $\ell+h^p$ and $\ell-t+(h+t)^p$. The length is at most $m+t+h\le n$, both answers are $O(n)$, and the gap is at least $pth^{p-1}-t=\Omega(t h^{p-1})$. Hence the relative error intervals are disjoint for our choice of constants. The referee succeeds with probability at least $2/3$ in either case, so the two transcript distributions have total variation distance at least $1/3$.

Apply Lemma~\ref{lem:and}, treating the bits of elements other than $x$ assigned to each player as part of its private randomness. If $J_x=i$, the two transcript laws given the value of $X_x$ are exactly $P_0$ and $P_i$. The information about a fair bit given such an observation is at least a constant times $\mathsf h^2(P_0,P_i)$. To see this, write $P=(P_0+P_i)/2$. The information is the average of the two relative entropies to $P$. Each relative entropy is at least $2\mathsf h^2(\cdot,P)/\ln 2$, by $-\ln u\ge1-u$ applied to the square root of the likelihood ratio, and $\mathsf h$ satisfies the triangle inequality. Averaging over the uniform $J_x$ now gives $I(X_x;\Pi\mid J)=\Omega(1/t)$.

The bits of $X$ are independent given $J$. Hence for an algorithm using $s$ bits of space,
\[
          t(s+O(\log n))\ \ge\ I(X;\Pi\mid J)
              \ \ge\ \sum_x I(X_x;\Pi\mid J)=\Omega(m/t).
\]
As $m/t^2=\Theta(n^{1-2/p}/\eps^2)$ dominates $\log n$, this proves the desired lower bound.

\end{document}